\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[textwidth=160mm,top=24mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\DeclareMathSizes{10}{10}{8}{6}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{navy}{RGB}{21,53,92}
\definecolor{teal}{RGB}{0,104,99}
\definecolor{rust}{RGB}{158,65,26}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=teal,
 pdftitle={Hamiltonian and Longest Paths with Prescribed Endpoints in Convex Bipartite and Interval Graphs},
 pdfauthor={Naohito Matsumoto, Masashi Kiyomi}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\trace}{\operatorname{tr}}
\newcommand{\iso}{\operatorname{Iso}}

\newcommand{\conf}{\mathcal{M}}
\newcommand{\cc}{\operatorname{cc}}
\newcommand{\rk}{\rho}
\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\SH}{\operatorname{SH}}
\newcommand{\dir}{\mathrm{Dir}}
\newcommand{\pathok}{\mathrm{Path}}

\newcommand{\outset}{\mathrm{Exit}}

\newcommand{\headset}{\mathrm{Head}}

\newcommand{\coord}{\mathrm{coord}}
\newcommand{\eql}{\mathcal{E}}
\newcommand{\heads}{\mathcal{L}}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\makeatletter
\def\ps@running{\def\@oddhead{\small\color{navy}\itshape Paths with prescribed endpoints in convex bipartite and interval graphs\hfil\upshape\thepage}
\let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newcommand{\wval}{\operatorname{Val}}
\newcommand{\finish}{\operatorname{Finish}}
\newcommand{\piece}{\operatorname{Piece}}
\newcommand{\loc}{\mathsf{Tab}}
\newcommand{\Aux}{\mathsf{Aux}}
\newcommand{\Acc}{\mathsf{Acc}}

\numberwithin{equation}{section}

\title{\LARGE\bfseries\color{navy}Hamiltonian and Longest Paths\\[3pt]
with Prescribed Endpoints in Convex Bipartite\\[3pt]
and Interval Graphs}
\author{Naohito Matsumoto \and Masashi Kiyomi}
\date{}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We study paths with two prescribed endpoints in convex bipartite graphs
and in interval graphs. Let $F$ be a set of at most two vertices of a
convex bipartite graph $B$ on $n\ge 2$ vertices. We prove that $B$ has
a Hamiltonian path whose endpoints include $F$ if and only if $B-Z$ has
at most $1+|Z\setminus F|$ connected components for every
$Z\subseteq V(B)$. The proof extends to overlapping sets of possible
endpoints on the larger side when the two sides differ in size by one
and the smaller side carries the convex order. The proof yields an $O(n^4)$-time algorithm when a convex order is supplied.

We represent a Hamiltonian path in an interval graph as a Hamiltonian
path in a convex bipartite graph. Between each pair of consecutive
intervals on the path we insert a point in their intersection, using
a distinct copy for each edge. The challenge is to choose how many
copies to place at each coordinate. We use Hall-type inequalities to
make these choices one piece of the path at a time. Given an interval
model, our algorithm decides in $O(n^9)$ time which pairs of vertices
can be the endpoints of a Hamiltonian path and constructs a path for
any requested feasible pair within the same bound.

For both graph classes, we give an \(O(n^{12})\)-time algorithm for finding a longest path between two prescribed vertices. More generally, when vertices have arbitrary rational weights, our algorithm finds a path of maximum total vertex weight between two prescribed vertices using \(O(n^{12})\) arithmetic operations and comparisons.

We keep the algorithms short and do not try to optimize the exponents.
\end{abstract}

\section{Introduction}\label{sec:intro}

We study two problems on paths with prescribed endpoints. In the
\emph{Hamiltonian path problem with two prescribed endpoints}, we are
given a graph and two distinct vertices $s,t$, and we ask for a
Hamiltonian path whose endpoints are $s$ and $t$. In the
\emph{maximum-weight path problem}, the vertices carry rational
weights, possibly negative, and we ask for an $s$--$t$ path, not
necessarily spanning, of maximum total weight. With unit weights this
is the longest $s$--$t$ path problem. Both problems are NP-hard in
general graphs. We consider them on convex bipartite graphs and on
interval graphs, both defined in Section~\ref{sec:background}. Both classes admit linear-time algorithms for Hamiltonian cycles.
For paths, prescribing the endpoints changes which parts of the
graph can be visited in a single traversal.

A simple necessary condition guides our approach. If a graph has a
Hamiltonian path between $s$ and $t$, deleting either endpoint leaves
a connected graph. Deleting an internal vertex can leave two
components. More generally, deleting any vertex set $Z$ leaves at most
$1+|Z\setminus\{s,t\}|$ components, because the path falls into at most
that many pieces. We ask when these deletion bounds suffice and how
to construct a path when they hold. For a path that need not be
spanning, a further question is which vertices can be selected
together.

\subsection{Background}\label{sec:background}

A bipartite graph is convex on one side if that side admits an order
in which every neighborhood of a vertex on the opposite side is
consecutive. We call such an order a \emph{convex order}.
A graph $H$ is \emph{1-tough} if deleting any vertex set $Z$ that
leaves more than one component leaves at most $|Z|$ components.
Chv\'atal~\cite{Chvatal} introduced toughness as a
necessary condition for Hamiltonian cycles. M\"uller~\cite{Muller}
proved NP-completeness of the cycle problem on chordal bipartite
graphs and gave a linear-time algorithm on convex bipartite graphs.

Write $P$ for the ordered side and $U$ for the other side.
Asdre and Nikolopoulos~\cite[Corollaries 5.1 and 5.2]{AN10} used an
auxiliary interval graph to solve the Hamiltonian path problem in
polynomial time when $|P|=|U|$ or $|P|=|U|+1$. Their result for one
prescribed endpoint covers the same sizes, with the endpoint in $U$
in the balanced case. They related the remaining case $|U|=|P|+1$
to prescribing both endpoints in an interval graph.

Kowsika, Divya, and Sadagopan~\cite{KDS} established sufficiency of
the toughness condition for cycles in 2-connected convex bipartite
graphs (Theorem~6 of their preprint). They gave a linear-time
path algorithm for a monotone subclass and identified the complexity
of Hamiltonian path with unrestricted endpoints on general convex
bipartite graphs as open.

Adding a vertex adjacent exactly to $s,t$ turns an endpoint path
problem into a cycle problem. The added vertex may destroy convexity.
For instance, closing the path on five vertices gives a six-cycle.
On either side of this cycle the three neighborhoods are all
two-element subsets of a three-element set. Only two of these subsets
can be consecutive in a linear order. A preprint of
Iljicevs~\cite{Iljicevs} reports a polynomial-time algorithm for cycles
with neighborhoods consisting of at most two intervals. For vertices $s,t$ on the interval side, the added
point can be placed last, creating at most two blocks per
neighborhood. That cycle result, if applied to this order, would
give a decision procedure for this case. Our deletion criterion
and its proof are independent of the preprint.

An interval graph is the intersection graph of closed intervals on
the line. Keil~\cite{Keil85} gave a linear-time algorithm for Hamiltonian
cycles in interval graphs. Arikati and Pandu Rangan~\cite{AP90} gave
a linear-time algorithm for minimum path cover, which includes the
Hamiltonian path problem. Damaschke~\cite{Dam93} studied paths in
interval and circular-arc graphs. For one prescribed endpoint, Asdre
and Nikolopoulos~\cite{AN10} gave a polynomial-time path cover algorithm,
and Li and Wu~\cite{LW} obtained a linear-time algorithm. Several
prescribed endpoints can be handled on proper interval
graphs~\cite{MU10}. The problem of prescribing both endpoints in general
interval graphs goes back to Damaschke~\cite{Dam93}, as discussed
by Asdre and Nikolopoulos~\cite{AN10} and Broersma et al.~\cite{BFGKPP15}.
Beisegel et al.~\cite{BKKRS25} listed its complexity as open.
A related universal question asks whether \emph{every}
pair can be joined by a Hamiltonian path. Broersma et al.~\cite{BFGKPP15}
gave a linear-time algorithm for this property on interval graphs.
A negative answer to that question leaves the feasibility of an
individual pair undetermined.

Ioannidou, Mertzios, and Nikolopoulos~\cite{IMN11} gave a polynomial
algorithm for a longest path in an interval graph with free endpoints.
Giannopoulou, Mertzios, and Niedermeier~\cite{GMN17} studied the running
time in terms of the distance to proper interval graphs. With prescribed
endpoints, the longest path problem already contains the corresponding
Hamiltonian path problem. Allowing negative weights also rules out
certain insertion arguments. For example, three identical intervals
with weights $2,3,-10$ and the first two as endpoints have a unique
optimal vertex set of size two.

\subsection{Results}

We first fix some conventions. All paths are simple. The weight of a
path is the sum of its vertex weights, including both endpoints. The
size of a path is its number of vertices. For a vertex set $Z$, $H-Z$
denotes the graph obtained from $H$ by deleting $Z$ and all incident
edges. We write $n$ for the total number of vertices of the input graph
and $\cc(H)$ for the number of components of $H$, with $\cc(H)=0$ when $V(H)=\emptyset$. Time bounds count elementary operations on
integers of $O(\log(n+1))$ bits, with constant-time comparison of input
coordinates. In the weighted problem we count arithmetic operations
and comparisons on weights. Section~\ref{sec:weighted} shows that all
these numbers have polynomial bit length.

Our first result answers the question of Kowsika, Divya, and
Sadagopan for paths. On convex bipartite graphs the deletion bounds
above are not only necessary but also sufficient. The same holds when
only one endpoint, or none, is prescribed. This yields the following
characterization.

\begin{theorem}[Deletion criterion]\label{main:criterion}
Let $B$ be a convex bipartite graph on $n\ge 2$ vertices, and let
$F\subseteq V(B)$ with $|F|\le2$. There is a Hamiltonian path having
every member of $F$ as an endpoint if and only if
\[
 \cc(B-Z)\le 1+|Z\setminus F|\qquad(Z\subseteq V(B)).
\]
For $F=\{s,t\}$ this is equivalent to 1-toughness of the graph
obtained by adding a vertex with neighborhood $\{s,t\}$.
\end{theorem}

The criterion quantifies over all vertex sets, so it does not directly
give an efficient test. Its proof, however, removes one or two pieces
at a time and makes only one recursive call per step. This gives an
algorithm.

\begin{theorem}[Convex bipartite graphs]\label{main:convex}
Given a convex order, the path in Theorem~\ref{main:criterion} can be
found, or its nonexistence decided, in $O(n^4)$ time.
\end{theorem}

For interval graphs we use the convex bipartite graph whose two
sides are the input intervals and a multiset of points on the line.
An interval is adjacent to each point copy it contains. Ordering
the copies by coordinate makes every interval neighborhood consecutive.
A Hamiltonian path in the interval graph gives an alternating path
by inserting the smaller right endpoint of each consecutive pair
of intervals between them. Even if several edges use the same
coordinate, each needs its own copy. Conversely, removing the point
copies from such a path recovers the original interval sequence.

The deletion criterion applies once the copies have been chosen.
Applying it directly to the interval graph can give a false positive,
as the triangle with a pendant vertex in Example~\ref{ex:triangle}
shows. We choose the $n-1$ copies by decomposing the path at tight
Hall inequalities. This yields the following result.

\begin{theorem}[Interval graphs]\label{main:interval}
Given an interval model and a pair of distinct vertices $s,t$, one
can find a Hamiltonian $s$--$t$ path or decide its nonexistence in
$O(n^9)$ time. Within the same time bound one can
decide, for all pairs of distinct vertices simultaneously, whether
they are the endpoints of a Hamiltonian path.
\end{theorem}

If vertices may be omitted, we can supply enough copies of every
coordinate in advance. The choice is then which intervals and which
copies to use. The same decomposition, combined with a dynamic program
over the selected vertices, handles arbitrary rational weights on both
graph classes.

\begin{theorem}[Signed vertex weights]\label{main:weight}
Given a convex bipartite graph with a convex order or an interval
graph with an interval model, rational vertex weights, and two distinct
vertices $s,t$, a maximum-weight $s$--$t$ path can be constructed
with $O(n^{12})$ arithmetic operations and comparisons. The algorithm reports infeasibility if no such
path exists. In particular, a longest $s$--$t$ path can be found in
$O(n^{12})$ time.
\end{theorem}

For a fixed pair, assigning unit weights and testing whether the
optimum equals $n$ also decides Hamiltonicity. The separate algorithm
of Theorem~\ref{main:interval} uses simpler counting tests and answers
all endpoint pairs in one computation. We make no attempt to
optimize the exponents in these bounds. An interval model can be
obtained by interval recognition using PQ-trees~\cite{BL76}.

\subsection{Proof strategy}

We call the ordered side of a convex bipartite graph its
\emph{points}. A vertex on the other side sees a consecutive block of
points, and we call it an \emph{interval}. For a spanning path, each
interval needs either one or two incident path edges. Section~\ref{sec:prelim} assigns these demands
to slots at the ends of the point order and between consecutive points.
Each pair of consecutive points forms a \emph{gap}.
When the points of a gap lie in different components, exchanging
the point ends of its two assigned edges merges those components. This gives
a local construction from \emph{strict Hall inequalities}. These are
Hall's inequalities for matching points to intervals, with one unit of
slack on every nonempty proper set of points (Section~\ref{sec:prelim}).

Section~\ref{sec:statement} proves the deletion criterion first when
the interval side has one more vertex than the point side, and allows
two sets of possible endpoints on the interval side. Equality in a
counting bound identifies a piece of the graph that can be removed.
The possible attachments of that piece form a new endpoint set. The
central issue is that a single surviving vertex may be the only
candidate for both ends. We handle this case by restoring a carefully
chosen subset of deleted points. Section~\ref{sec:algorithm} implements
the reduction with a single recursive call per step and treats
arbitrary endpoint positions.

\paragraph{Two choices for interval graphs.}
The representation in Section~\ref{sec:iv} leads to two ways of
choosing the vertices of the alternating path.
\begin{itemize}
\item For a Hamiltonian path we must keep every interval. We choose
how many of the $n-1$ points to place at each coordinate.
Sections~\ref{sec:recurrence} and~\ref{sec:intervalalgorithm} show how to make these
choices one piece at a time.
\item For a maximum-weight path we can supply enough copies in
advance and choose which intervals and copies to use. The recurrence
in Section~\ref{sec:outer} allows both kinds of omission.
Section~\ref{sec:weighted} optimizes the selection.
\end{itemize}
In both cases we ask the same question. Can we finish the path
with the two current endpoints? If the strict Hall tests do not
certify a completion, any witnessing path must have a piece we can
remove from one end. The two algorithms differ in how they find
that piece.

\paragraph{Organization.}
Figure~\ref{fig:roadmap} shows how the sections depend on each other.
Section~\ref{sec:prelim} contains the gap lemma, which every later
construction uses. Sections~\ref{sec:statement} and~\ref{sec:algorithm}
prove Theorems~\ref{main:criterion} and~\ref{main:convex}.
Section~\ref{sec:iv} introduces the copies of coordinates.
Section~\ref{sec:recurrence} decomposes a path into pieces, and
Section~\ref{sec:intervalalgorithm} proves Theorem~\ref{main:interval}.
Section~\ref{sec:weighted} proves Theorem~\ref{main:weight}. A reader
interested only in interval graphs may skip Sections~\ref{sec:statement}
and~\ref{sec:algorithm}. The algorithm for Theorem~\ref{main:interval}
needs only Section~\ref{sec:prelim}, the definitions in
Sections~\ref{sec:iv}.1--\ref{sec:iv}.2, Section~\ref{sec:recurrence}
and Section~\ref{sec:intervalalgorithm}. Sections~\ref{sec:statement}
and~\ref{sec:algorithm} enter only through Theorem~\ref{th:ivcut}, which
certifies the multiplicity vector.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,
  box/.style={draw=navy,rounded corners=2pt,align=center,inner sep=3pt,minimum height=8mm,text width=34mm},
  thm/.style={draw=teal,fill=teal!8,rounded corners=2pt,align=center,inner sep=3pt,minimum height=7mm,text width=30mm},
  arr/.style={->,>=stealth,navy!70,thick}]
\node[box] (s2) at (0,0) {\S\ref{sec:prelim} Gap lemma,\\ strict Hall};
\node[box] (s3) at (-5.0,-1.7) {\S\ref{sec:statement} Characterization\\ with endpoint sets};
\node[box] (s4) at (-5.0,-3.4) {\S\ref{sec:algorithm} Arbitrary endpoints,\\ algorithm};
\node[box] (s5) at (0,-1.7) {\S\ref{sec:iv} Copies of\\ coordinates};
\node[box] (s6) at (0,-3.4) {\S\ref{sec:recurrence} Block\\ decomposition};
\node[box] (s7) at (0,-5.1) {\S\ref{sec:intervalalgorithm} Interval graph\\ algorithm};
\node[box] (s8) at (5.0,-3.4) {\S\ref{sec:weighted} Maximum-weight\\ paths};
\node[thm] (t12) at (-5.0,-5.1) {Theorems~\ref{main:criterion}, \ref{main:convex}};
\node[thm] (t3) at (0,-6.7) {Theorem~\ref{main:interval}};
\node[thm] (t4) at (5.0,-5.1) {Theorem~\ref{main:weight}};
\draw[arr] (s2)--(s3); \draw[arr] (s3)--(s4); \draw[arr] (s4)--(t12);
\draw[arr] (s2)--(s5); \draw[arr] (s5)--(s6); \draw[arr] (s6)--(s7); \draw[arr] (s7)--(t3);
\draw[arr] (s5)--(s8); \draw[arr] (s6)--(s8); \draw[arr] (s8)--(t4);
\draw[arr] (s2.east) to[out=0,in=90] (s8.north);
\end{tikzpicture}
\caption{Dependencies between the sections. Section~\ref{sec:weighted}
uses Lemmas~\ref{lem:initial} and~\ref{lem:twoblocks} from Section~\ref{sec:recurrence} and
Lemma~\ref{lem:fixedgraph} from Section~\ref{sec:iv}. The construction
of a path from a selected vertex set in Section~\ref{sec:weighted} uses
Corollary~\ref{cor:strict} from Section~\ref{sec:prelim}.}
\label{fig:roadmap}
\end{figure}

\section{Preliminaries and the gap lemma}\label{sec:prelim}

The input graphs are finite, simple, and undirected. The construction
in Section~\ref{sec:slots} temporarily allows parallel edges.
Recall that a graph is
\emph{1-tough} if $\cc(H-Z)\le |Z|$ whenever $\cc(H-Z)>1$.
Every graph with a Hamiltonian cycle is 1-tough~\cite{Chvatal}.

We write $B=(U\sqcup P,E)$ for a bipartite graph with a specified
order on the \emph{points} $P$. It is \emph{convex on $P$} if for
every $x\in U$ its neighborhood $N(x)$ is empty or consecutive in
that order. We refer to $U$ as the interval side. A nonempty
consecutive set is a \emph{block}. Unless otherwise specified,
a subset of the ordered side carries the induced order. An interval
vertex \emph{sees} a point when they are adjacent, and sees a point
set when it sees at least one member. We also call a vertex of $U$
an \emph{interval}, identifying it with its neighborhood for purposes
of the order. Vertices with the same neighborhood remain distinct.
For $q_i\le q_j$ in an ordered point set, $[q_i,q_j]$ denotes the
block from $q_i$ through $q_j$, inclusive.

\subsection{Ordinary and strict Hall inequalities}

For the Hall tests, let $Q=\{q_1<\cdots<q_h\}$ be a nonempty
ordered point set and $W$ a family of vertices on the other side.
Write $N_Q(x)=N(x)\cap Q$ for $x\in W$. Restricting a convex order
to a subset preserves consecutiveness in the induced order.
We use $\ind{\cdot}$ for an indicator. It is one if the enclosed condition holds and zero otherwise.

For $L\subseteq Q$, we say that $x$ is \emph{confined to} $L$
relative to $Q$ if $N_Q(x)\subseteq L$. Thus confinement depends
on the current point set. It holds even if $N_Q(x)$ is empty.

For $|W|=|Q|$, write $\SH(W,Q)$ if all $N_Q(x)$, $x\in W$, are
nonempty and
\begin{equation}\label{eq:strict}
 |\{x\in W:N_Q(x)\subseteq L\}|\le |L|-1
 \qquad(\varnothing\ne L\subsetneq Q).
\end{equation}
Put $T=Q\setminus L$. Exactly $|W|-|N_W(T)|$ vertices are
confined to $L$, where $N_W(T)$ consists of the vertices of $W$
seeing a point of $T$. Thus~\eqref{eq:strict} says
$|N_W(T)|\ge |T|+1$ for every nonempty proper $T\subset Q$.
Together with nonempty neighborhoods this characterizes elementary
bipartite graphs~\cite[Theorem~4.1.1]{LP86}. For $|Q|=1$ we simply
require the unique edge. Replacing $|L|-1$ by $|L|$ gives ordinary
Hall, since the nonempty neighborhoods give $N_W(Q)=W$.

\subsection{The gap lemma}\label{sec:slots}

For the gap lemma let $|W|=h+1$ and $|Q|=h\ge1$. We seek a spanning path with
both endpoints in $W$. Each point
of $Q$ must therefore have degree two. Call a position reserved for
one incident edge a \emph{slot}. Give each point one slot on its
left and one on its right in the given order. A gap between
consecutive points $q_i,q_{i+1}$ thus receives the
right incidence of its left point and the left incidence of its right
point. The two outermost slots are the \emph{end slots}. We require
each interval assigned to a gap to see \emph{both} points, so that we
can later exchange the two incidences. The two intervals assigned to
a gap may be different. Each interval vertex has a \emph{demand}
equal to its required degree in the path.

For a block $L$, an interval confined to $L$ can use only slots of
internal gaps and any end slots in $L$. This count gives the right
side of~\eqref{eq:slots}. The lemma shows that these local capacity
bounds suffice even though the path may visit the points in a
different order.

\begin{lemma}[Gap lemma]\label{lem:gap}
Let $W$ consist of $h+1$ vertices with nonempty neighborhoods in $Q$.
All neighborhoods are consecutive in the order of $Q$.
Specify two distinct vertices $a,b\in W$. Assign demand $d_a=d_b=1$
and $d_x=2$ for $x\in W\setminus\{a,b\}$. Suppose that for every
block $L=\{q_i,\ldots,q_j\}$,
\begin{equation}\label{eq:slots}
 \sum_{\substack{x\in W\\N_Q(x)\subseteq L}}d_x
 \le 2(|L|-1)+\ind{i=1}+\ind{j=h}.
\end{equation}
Then there is a Hamiltonian $a$--$b$ path on $W\sqcup Q$.
\end{lemma}

\noindent\textit{A three-point example.}
Let $a,b$ be the endpoints, and let the four neighborhoods be
\[
 N_Q(a)=\{q_1\},\quad N_Q(b)=\{q_1,q_2\},\quad
 N_Q(x)=Q,\quad N_Q(y)=\{q_2,q_3\}.
\]
In Figure~\ref{fig:incidences}, $\sigma_{\leftarrow}$ and
$\sigma_{\rightarrow}$ are the two end slots. At gap $i$, the slots
$\tau_i^-$ and $\tau_i^+$ supply an edge at $q_i$ and $q_{i+1}$,
respectively. Each copy represents one required
incidence. For example, $a$ sees $q_1$ but cannot use the slot of
the first gap at $q_1$, since it misses $q_2$. Both copies of $x$
can use every slot. Read the matched intervals from left to right
in pairs to obtain the two neighbors of each point.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.64cm,y=1cm,font=\small]
\foreach \i/\name in {0/a,1/b,2/x_1,3/y_1,4/y_2,5/x_2}{
 \node at (\i,1.65) {$\name$};
}
\foreach \i/\name in {0/\sigma_{\leftarrow},1/\tau_1^-,2/\tau_1^+,3/\tau_2^-,4/\tau_2^+,5/\sigma_{\rightarrow}}{
 \node at (\i,0) {$\name$};
}
\foreach \i/\lo/\hi in {0/0/0,1/0/2,2/0/5,3/3/5,4/3/5,5/0/5}{
 \foreach \j in {\lo,...,\hi}{
  \ifnum\i=\j\relax\else\draw[black!35,thin] (\i,1.42)--(\j,.25);\fi
 }}
\foreach \i in {0,...,5}{\draw[teal,very thick] (\i,1.42)--(\i,.25);}
\foreach \i/\j in {0/1,2/2,4/3}{
 \draw[navy] (\i,-.24)--(\i,-.33)--(\i+1,-.33)--(\i+1,-.24);
 \node[navy] at (\i+.5,-.58) {$q_{\j}$};}
\node[anchor=east] at (-.43,1.65) {Copies};
\node[anchor=east] at (-.43,0) {Slots};
\node[anchor=east] at (-.43,-.58) {Points};
\end{tikzpicture}
\caption{All eligible pairs are shown. The six thick vertical edges
form a perfect matching. The subscripts on $x$ and $y$ distinguish
copies of the same interval vertex. Each bracket groups the two
slots incident with one point.}\label{fig:incidences}
\end{figure}

The matching gives the path $a,q_1,b$ and the cycle $x,q_2,y,q_3,x$.
The first gap supplies the edges $bq_1$ and $xq_2$. Exchanging their
point ends joins the two components, as shown in
Figure~\ref{fig:exchange-demo}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.06cm,y=.86cm,font=\small,
 pt/.style={circle,draw=navy,fill=navy!6,minimum size=6mm,inner sep=1pt},
 iv/.style={draw,minimum size=6mm,inner sep=1pt}]
\node[anchor=east] at (-.65,.5) {Before};
\node[iv] (a) at (0,.5) {$a$};
\node[pt] (q) at (1.5,.5) {$q_1$};
\node[iv] (b) at (3,.5) {$b$};
\node[iv] (x) at (5,1.05) {$x$};
\node[pt] (r) at (7,1.05) {$q_2$};
\node[iv] (y) at (7,-.05) {$y$};
\node[pt] (t) at (5,-.05) {$q_3$};
\draw (a)--(q) (r)--(y)--(t)--(x);
\draw[rust,very thick,dashed] (q)--(b) (x)--(r);
\node[anchor=east] at (-.65,-1.25) {After};
\foreach \j/\v/\k in {0/a/iv,1/q_1/pt,2/x/iv,3/q_3/pt,4/y/iv,5/q_2/pt,6/b/iv}
 \node[\k] (u\j) at (1.17*\j,-1.25) {$\v$};
\draw (u0)--(u1) (u2)--(u3)--(u4)--(u5);
\draw[teal,very thick] (u1)--(u2) (u5)--(u6);
\end{tikzpicture}
\caption{The exchange replaces the dashed edges by the thick solid
edges. Both $b$ and $x$ see $q_1$ and $q_2$. The resulting path visits
the points in the order $q_1,q_3,q_2$.}\label{fig:exchange-demo}
\end{figure}

\begin{proof}
Make $d_x$ labeled copies of each $x$. Create two end slots
$\sigma_{\leftarrow},\sigma_{\rightarrow}$ and, for each gap between $q_i$ and
$q_{i+1}$, two slots $\tau_i^-,\tau_i^+$. Use the order
\[
 \sigma_{\leftarrow},\ \tau_1^-,\tau_1^+,\ \ldots,\
 \tau_{h-1}^-,\tau_{h-1}^+,\ \sigma_{\rightarrow}.
\]
A copy fits an end slot if its vertex sees the corresponding end point.
It fits either slot of a gap if its vertex sees both incident points.
For $h=1$ the two end slots are distinct and both refer to $q_1$.

\proofstep{A matching of copies to slots}
For a block $L$ let $\mathrm{Slots}(L)$ consist of both slots of
each gap internal to $L$ and the end slots whose points lie in $L$.
Its size is the right side of~\eqref{eq:slots}. The slots eligible
for a copy of $x$ are precisely $\mathrm{Slots}(N_Q(x))$, a consecutive
set in slot order.

To verify Hall's condition, fix any subfamily of copies. Cut $Q$
at every gap whose two points are seen together by no member of
the subfamily. Each copy's neighborhood lies in one resulting
block $L$, by consecutiveness. For each block containing at least
one such neighborhood, the copies in that block collectively fit
every slot of $\mathrm{Slots}(L)$. Indeed, each internal gap was
left uncut, so some copy sees both its points. This also accounts
for any end slot of a nonsingleton block. In a singleton block
the copies there see its only point and hence fit any end slot there.

By~\eqref{eq:slots}, the number of copies in each block is at most
$|\mathrm{Slots}(L)|$. The slot sets are disjoint, so summing gives
Hall's condition. Hall's theorem~\cite{Hall} now matches all copies
to distinct slots.
There are $2+2(h-1)=2h$ copies and $2h$ slots, so every slot is used.

\proofstep{Turning a matching into one path}
For an end slot put an edge from its matched vertex to the end point.
For $\tau_i^-$ put an edge to $q_i$ and for $\tau_i^+$ an edge to
$q_{i+1}$. Discard the copy labels but retain the slot labels on
edges. Every point has degree two, including the case $h=1$.
Each vertex of $W$ has its prescribed degree. The two odd-degree
vertices lie in one component by the degree-sum formula in each
component. As the maximum degree is two, that component is an
$a$--$b$ path and all other components are cycles. Two parallel
edges may form a cycle of length two.

If several components remain, every component contains a point.
Some consecutive points $q_i,q_{i+1}$ must lie in different
components. The edges for their gap have the form $xq_i,yq_{i+1}$,
possibly with the two slot labels interchanged. Replace them by
$xq_{i+1},yq_i$. Both new edges exist because $x$ and $y$ see the
entire gap. If the old components are cycles, removing the two edges
opens two paths and the new edges form one cycle. If one component
is the $a$--$b$ path, removing its edge splits it in two and the opened
cycle joins the two pieces. In both cases degrees are preserved and
the component count decreases by one. Each gap still has one edge
to each incident point, so the argument may be repeated. The final
connected multigraph is a path. It has no parallel pair since such a
pair would exhaust the degrees of its ends and form a separate cycle.
\end{proof}

\begin{corollary}[Two uses of strict Hall]\label{cor:strict}
In both parts let $Q=\{q_1<\cdots<q_h\}$ with $h\ge1$ and assume
that each vertex of $W$ has a consecutive neighborhood in $Q$.
\begin{enumerate}
\item[\rm(a)] If $\SH(W,Q)$ holds, then for every $a\in W$ and every
$q\in\{q_1,q_h\}$ there is a spanning path from $a$ to $q$ on $W\sqcup Q$.
\item[\rm(b)] Let $|W|=h+1$ and let $a,b\in W$ be distinct. If
$\SH(W\setminus\{a\},Q)$ and $\SH(W\setminus\{b\},Q)$ hold,
there is a Hamiltonian $a$--$b$ path on $W\sqcup Q$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (a), introduce one auxiliary vertex adjacent only to $q$, and make
it and $a$ the endpoints in Lemma~\ref{lem:gap}. On a proper block
$L$ the total demand is at most $2(|L|-1)+\ind{q\in L}$. The last
term is at most the number of end slots of $L$. The total demand on
$Q$ is $2h$. Remove the auxiliary endpoint from the resulting path.
Its only neighbor, $q$, becomes the desired endpoint.

For (b), both endpoint-deleted families have nonempty neighborhoods,
and their union contains every vertex of $W$. Add the two inequalities
\eqref{eq:strict} for a proper block. Each confined internal vertex
contributes twice, each confined endpoint once. The sum is at most
$2(|L|-1)$, which implies~\eqref{eq:slots}. Equality holds for the
full block in~\eqref{eq:slots} by the total demand. Apply the lemma.
\end{proof}

\section{A characterization of Hamiltonian paths in convex bipartite graphs}\label{sec:statement}

Throughout this section let $B=(U\sqcup P,E)$ be convex on
$P=\{p_1<\cdots<p_m\}$, where $m\ge1$ and $|U|=m+1$.
The first and last vertices of every Hamiltonian path must then belong
to $U$, since a path alternates between the two sides.
For a set of points $D$ define
\[
 \conf(D)=\{x\in U:N(x)\subseteq D\}.
\]
These are the vertices \emph{confined to} $D$, including either
endpoint if applicable. The inclusion is not required to be an equality.
For example, a vertex with $N(x)=\{p_2\}$ is confined to both
$\{p_2\}$ and $\{p_1,p_2\}$. An isolated vertex belongs to
$\conf(\varnothing)$.

The deletion criterion of Theorem~\ref{main:criterion} for two
prescribed endpoints $s,t\in U$ reads
$\cc(B-Z)\le |Z|+1-|Z\cap\{s,t\}|$. We prove a slightly more general
statement, because the proof removes a piece of the graph and then
asks for a path in the rest whose end must attach to that piece.
The possible attachment vertices form a set, so the induction needs
sets of candidates for the endpoints rather than single vertices.

Thus one endpoint is chosen from $S_1\subseteq U$
and the other from $S_2\subseteq U$. The sets may overlap.
We refer to the two positions at the ends of an oriented path as
\emph{roles} 1 and 2. A vertex of $S_1$ is a \emph{candidate} for role 1,
and a vertex of $S_2$ is a candidate for role 2. When a candidate is
chosen to fill a role, we call it the \emph{representative} of that role.
A pair is \emph{admissible} if its members are distinct and can be
ordered as $a\in S_1$, $b\in S_2$. The \emph{rank} of $A\subseteq U$
is the maximum number of roles that distinct vertices of $A$ can
fill. Explicitly,
\[
 \rk_{S_1,S_2}(A)=
 \begin{cases}
 2 & \text{if $A$ contains an admissible pair},\\
 1 & \text{if $A$ meets $S_1\cup S_2$ but contains no admissible pair},\\
 0 & \text{if $A$ misses $S_1\cup S_2$}.
 \end{cases}
\]
For example, if $S_1\cap A=S_2\cap A=\{x\}$, then $\rk_{S_1,S_2}(A)=1$.
Equivalently, $\rk_{S_1,S_2}(A)$ is the maximum size of a matching
from two labeled roles to $A$, with neighborhoods $A\cap S_1$ and
$A\cap S_2$. Thus an element of $S_1\cap S_2$ may fill either role, but
cannot fill both. In matroid terminology, $\rk$ is the rank function
of the transversal matroid on $U$ presented by $(S_1,S_2)$~\cite{EF65}.
Its independent pairs are exactly the admissible pairs.
We suppress the subscript only while the candidate
sets are fixed.

\begin{theorem}[Endpoint sets]\label{th:sets}
Let $B$ be convex on $P$, with $|U|=|P|+1$ and $|P|\ge1$.
For any $S_1,S_2\subseteq U$, the following equivalence holds.
There is a Hamiltonian path in $B$ with an admissible pair of endpoints
if and only if, for every $Z\subseteq V(B)$,
\begin{equation*}\tag{Rank}\label{eq:rank}
 \cc(B-Z)\ \le\ |Z|-1+\rk_{S_1,S_2}(U\setminus Z).
\end{equation*}
\end{theorem}

For $S_1=\{s\}$ and $S_2=\{t\}$, the last term counts exactly the
prescribed endpoints outside $Z$. For general $S_1,S_2$, however,
the maximizing representatives may depend on $Z$. The theorem yields
a single path with a single pair of endpoints.

\subsection{Necessity}\label{sec:elementary}

\begin{proof}[Proof of necessity in Theorem~\ref{th:sets}]
List the vertices along a witnessing path. The deleted vertices,
in their path order, delimit $|Z|+1$ possibly empty strings of
surviving vertices. Deleting an endpoint makes the corresponding
outer string empty. For $Z=\varnothing$ the unique string is the
entire path. For nonempty $Z$ the two outer strings are distinct.
If $e$ endpoints survive, at most $|Z|-1+e$ strings are nonempty.
Adding other edges of $B-Z$ cannot increase the number of components.
Since $e\le\rk(U\setminus Z)$, this proves~\eqref{eq:rank}.
\end{proof}

\subsection{Minimal equality sets}\label{sec:minima}

We now prove sufficiency in Theorem~\ref{th:sets}. The idea is to
find the places where the path has no freedom. For each proper subset $D$ of $P$, we first show
that~\eqref{eq:rank} allows at most $|D|$ intervals confined to $D$.
We focus on the inclusion-minimal nonempty proper sets attaining
equality. Each is a block on which we can build a path locally.
The remainder of the proof distinguishes how these minimal sets
look and either builds the path directly or removes them and recurses.

Assume~\eqref{eq:rank}. For $Z=\varnothing$ its right side is at most
one, so $B$ is connected and $\rk(U)=2$; in particular no neighborhood
is empty. Now let $D\subsetneq P$ and delete $D$. Every
$x\in\conf(D)$ survives with all of its neighbors deleted, so it
becomes an isolated vertex, and distinct such vertices are distinct
components. Since $D\ne P$, some point survives as well and lies in
yet another component. As the right side of~\eqref{eq:rank} for
$Z=D$ is at most $|D|+1$, we obtain
\begin{equation}\label{eq:capacity}
 |\conf(D)|+1\le\cc(B-D)\le |D|+1,\qquad |\conf(D)|\le |D|.
\end{equation}
Call a nonempty proper set $J\subsetneq P$ an \emph{equality set}
if $|\conf(J)|=|J|$, and let $\eql$ be the family of inclusion-minimal
equality sets. Equality is tested on all of $U$, including candidates
for either endpoint. The next lemma collects the two properties of
minimal equality sets that drive the proof: each one carries a local
path, and they cannot be packed densely.

\begin{lemma}\label{lem:min}
Every member $J$ of $\eql$ is a block and satisfies $\SH(\conf(J),J)$.
For any pairwise disjoint equality sets $J_1,\ldots,J_\ell$,
\begin{equation}\label{eq:packing}
 \ell\le \rk\left(\bigcup_{i=1}^{\ell}\conf(J_i)\right)\le 2.
\end{equation}
\end{lemma}
\begin{proof}
For the first claim, split an equality set into its maximal blocks.
Since neighborhoods are nonempty and consecutive, each vertex confined
to the set is confined to exactly one of these blocks. Summing the
inequalities~\eqref{eq:capacity} over the blocks therefore yields
equality only if every block is itself an equality set, and
minimality leaves just one block. For the strict Hall inequalities let
$\varnothing\ne L\subsetneq J$. The vertices of $\conf(J)$ confined to
$L$ are exactly those of $\conf(L)$, and since $L$ is not an equality
set, \eqref{eq:capacity} and integrality bound their number by $|L|-1$.

For the second claim we delete every interval outside
$A=\bigcup_i\conf(J_i)$ and count components. The families
$\conf(J_i)$ are disjoint, because a vertex with a nonempty
neighborhood cannot be confined to two disjoint sets; hence
$|A|=\sum_i|J_i|$. After deleting $U\setminus A$, the points outside
all $J_i$ are isolated, and points in different $J_i$ lie in different
components, since every surviving interval is confined to one $J_i$.
Applying~\eqref{eq:rank} gives
\[
 m-|A|+\ell\le \cc(B-(U\setminus A))
 \le (m+1-|A|)-1+\rk(A).
\]
and cancelling $m-|A|$ on the two sides proves~\eqref{eq:packing}.
\end{proof}

\paragraph{How the minimal sets guide the proof.}
By Lemma~\ref{lem:min} and Corollary~\ref{cor:strict}(a), a minimal
equality set $J$ supplies a path on $\conf(J)\sqcup J$ that starts at
any chosen member of $\conf(J)$ and ends at either extreme point of
$J$. For brevity, the rank of a block $J$ means $\rk(\conf(J))$. The
question is how to connect this local path to the rest of the graph,
and the answer depends on the shape of $\eql$.
Figure~\ref{fig:cases-guide} lists the cases in the order in which we
treat them. In the first three rows we can build the whole path at
once (Section~\ref{sec:minima}). In the last two rows we remove the
blocks, and their possible attachment vertices become candidates for
an endpoint of the smaller path (Section~\ref{sec:reduction}); this
is why the induction allows sets of candidates.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.43cm,y=.72cm,font=\small]
\foreach \row/\desc/\result in {
4/No minimal set/Choose any admissible pair,
3/One block of rank two/Choose both ends inside,
2/An intersecting pair/Build directly or join two paths,
1/One block of rank one/Remove one block,
0/Two disjoint blocks only/Remove both blocks}{
 \node[anchor=west] at (-7.6,\row) {\desc};
 \node[anchor=west] at (13.6,\row) {\result};
 \draw[black!35] (3,\row)--(12,\row);
 \foreach \i in {3,...,12} \fill (\i,\row) circle (1.4pt);}
\foreach \y/\lo/\hi in {3/5/9,2/3/8,1/6/9,0/3/6}
 \draw[teal,very thick] (\lo,\y+.18)--(\hi,\y+.18);
\draw[rust,very thick] (7,1.82)--(12,1.82) (9,-.18)--(12,-.18);
\end{tikzpicture}
\caption{Cases for $\eql$. A bar spans the points in a minimal
equality set $J$, and its rank means $\rk(\conf(J))$. Lemma~\ref{lem:overlap} shows that
an intersecting pair exhausts $\eql$. If no pair intersects,
\eqref{eq:packing} allows at most two sets.}\label{fig:cases-guide}
\end{figure}

Several cases require one endpoint in one family of vertices and
the other endpoint in another, possibly overlapping, family. The next
observation says exactly when this is possible.

\begin{lemma}[Choosing representatives]\label{lem:select}
For $X,Y\subseteq U$, there is an admissible pair $x\in X$, $y\in Y$
if and only if
\[
 \rk(X)\ge1,\qquad \rk(Y)\ge1,\qquad \rk(X\cup Y)=2.
\]
\end{lemma}
\begin{proof}
By Rado's independent transversal theorem~\cite{Rado42}, we can
choose distinct representatives forming an independent set exactly
when the union of each subfamily has rank at least the size of that
subfamily. For the two sets $X,Y$ these are precisely the three
conditions above, since the rank is at most two.
\end{proof}

\subsubsection{Cases resolved without a recursive call}

If there is no minimal equality set, or a single one that can hold
both endpoints, then deleting either endpoint makes every Hall
inequality strict, and the gap lemma finishes the path in one step.

\begin{lemma}[Direct constructions]\label{lem:base}
Under~\eqref{eq:rank}, either of the following hypotheses suffices
to construct a Hamiltonian path with admissible endpoints.
\begin{enumerate}
\item[\rm(i)] If $\eql=\varnothing$, any admissible pair in $U$ works.
\item[\rm(ii)] If $\eql=\{J\}$ and $\rk(\conf(J))=2$, any admissible
pair in $\conf(J)$ works.
\end{enumerate}
\end{lemma}
\begin{proof}
In (i) a pair exists because $\rk(U)=2$. Since every equality set
contains an inclusion-minimal one, there is no equality set at all,
and integrality makes~\eqref{eq:capacity} strict on every nonempty
proper point set. Removing either chosen vertex preserves these strict
inequalities and leaves $m$ vertices with nonempty neighborhoods, so
Corollary~\ref{cor:strict}(b) gives the path.

In (ii) the rank hypothesis supplies a pair in $\conf(J)$. Every
equality set contains $J$ and hence confines both chosen vertices.
Deleting either of them therefore lowers the confined count of every
equality set by one, while all other sets already satisfy the strict
inequality and their counts cannot increase. Both strict tests hold,
and Corollary~\ref{cor:strict}(b) applies again.
\end{proof}

Two intersecting minimal equality sets may both confine the two
chosen endpoints. In that case the direct construction works.
Otherwise we join two paths at a single point.

\begin{lemma}[Intersecting minimal sets]\label{lem:overlap}
If distinct $J,K\in\eql$ intersect, then $\eql=\{J,K\}$.
In this case a Hamiltonian path with an admissible pair of endpoints
can be constructed using at most two applications of
Corollary~\ref{cor:strict}.
\end{lemma}
\begin{proof}
We first determine the shape of $\eql$. Put $J_0=J\cap K$ and
suppose $J\cup K\ne P$. Then $\conf(J)\cap\conf(K)=\conf(J_0)$ and
$\conf(J)\cup\conf(K)\subseteq\conf(J\cup K)$, and~\eqref{eq:capacity}
applied to $J\cup K$ and $J_0$ gives
\[
 |J|+|K|\le|\conf(J\cup K)|+|\conf(J_0)|
 \le |J\cup K|+|J_0|=|J|+|K|.
\]
Both upper bounds in the middle are then attained, so $J_0$ is an
equality set properly contained in $J$, contradicting minimality.
Thus $J\cup K=P$. Both sets are blocks by Lemma~\ref{lem:min}, and
neither contains the other, so we can name them so that $J$ is a
prefix and $K$ a suffix of the point order. No third minimal set
exists. One missing $J$ would be a proper subset of $K$. One meeting
$J$ would, by the same argument, cover $P$ together with $J$ and hence
be a suffix. But two distinct suffixes are nested, and the larger one
could not be inclusion-minimal.

Next we measure the overlap. Since $J_0$ is a nonempty proper subset
of $J$, minimality gives $|\conf(J_0)|\le|J_0|-1$. On the other
hand,
\[
 m+1\ge|\conf(J)\cup\conf(K)|
 =|J|+|K|-|\conf(J_0)|=m+|J_0|-|\conf(J_0)|.
\]
Both inequalities are therefore equalities, giving
\begin{equation}\label{eq:overlap}
 |\conf(J_0)|=|J_0|-1,\qquad \conf(J)\cup\conf(K)=U.
\end{equation}

\proofstep{Choosing the ends}
We place one endpoint in each confined family. By~\eqref{eq:packing}
both $\conf(J)$ and $\conf(K)$ have positive rank, and their union is
$U$ by~\eqref{eq:overlap}, which has rank two. Lemma~\ref{lem:select}
therefore gives an admissible pair $a\in\conf(J)$, $b\in\conf(K)$. If
both lie in $\conf(J_0)$, every equality set confines both, since it
contains $J$ or $K$. Then, as in Lemma~\ref{lem:base}(ii), deleting
either endpoint gives strict Hall, and Corollary~\ref{cor:strict}(b)
applies.

\proofstep{Constructing two paths with one common point}
Otherwise one endpoint lies outside $\conf(J_0)$; by reversing the
order and exchanging $(J,a)$ with $(K,b)$ if necessary, we may assume
$b\in\conf(K)\setminus\conf(J)$. We build a path from $a$ on all of
$J$ and a path from $b$ on the rest of $K$, joined at the last point of
$J$. Put
\[
 R=K\setminus J,\qquad V_R=\conf(K)\setminus\conf(J),\qquad q=\max J_0 .
\]
Here $q$ is the last point of $J$, as illustrated in
Figure~\ref{fig:overlap}. By Lemma~\ref{lem:min} and
Corollary~\ref{cor:strict}(a) there is a spanning path from $a$ to
$q$ on $\conf(J)\sqcup J$. For the second path it suffices to show
$\SH(V_R,R\cup\{q\})$, because $q$ is the first point of $R\cup\{q\}$.

The sizes match: $|V_R|=|K|-|\conf(J_0)|=|R|+1$ by~\eqref{eq:overlap},
and each vertex of $V_R$ sees $R$, since it is confined to $K$ but not
to $J$. Now let $\varnothing\ne L\subsetneq R\cup\{q\}$; we bound the
number of vertices of $V_R$ confined to $L$ by $|L|-1$. If $q\notin L$,
such a vertex cannot see any point of $J_0$, since its neighborhood
would then contain $q$ on the way to $R$. It was therefore confined to
$L$ originally, and minimality of $K$ gives the bound because
$L\subsetneq K$. If $q\in L$, put $L^*=J_0\cup(L\setminus\{q\})$,
a proper subset of $K$ since $L$ misses a point of $R$. All vertices in
question lie in $\conf(L^*)\setminus\conf(J_0)$, so their number is at
most
\[
 (|J_0|+|L|-1)-1-(|J_0|-1)=|L|-1 .
\]
This proves strict Hall, and Corollary~\ref{cor:strict}(a) gives a
spanning $b$--$q$ path on the second piece. The two vertex families
partition $U$ by~\eqref{eq:overlap}, and the two point sets meet only
at $q$. Concatenating the two paths at $q$ and writing $q$ only once
gives the desired path.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.38cm,y=.67cm]
\fill[navy!6] (.65,.5) rectangle (5.35,1.45);
\fill[teal!10] (3.65,-1.45) rectangle (7.35,-.5);
\draw[navy,very thick] (1,1)--(5,1) node[midway,above] {$J$};
\draw[teal,very thick] (4,-1)--(7,-1) node[midway,below] {$K$};
\draw[gray] (.7,0)--(7.3,0);
\foreach \j in {1,2,3,4,6,7}{
 \fill[navy] (\j,0) circle (2pt);
 \node[above,font=\small] at (\j,.03) {$p_{\j}$};
}
\fill[rust] (5,0) circle (2.6pt);
\node[above,rust,font=\small] at (5,.03) {$q$};
\draw[rust,dashed] (5,-1.45)--(5,-.16);
\draw[rust,dashed] (5,.54)--(5,1.45);
\draw[navy,thick] (1,-2.1)--(5,-2.1);
\draw[teal,thick] (5,-2.1)--(7,-2.1);
\fill[rust] (5,-2.1) circle (2.3pt);
\node[below,navy] at (3,-2.1) {$\conf(J)\ \text{on}\ J$};
\node[below,teal] at (6,-2.1) {$V_R\ \text{on}\ \{q\}\cup R$};
\end{tikzpicture}
\caption{The overlap in Lemma~\ref{lem:overlap}. Here
$J_0=\{p_4,p_5\}$ and $q=p_5$. The first path uses both points of $J_0$.
Only $q$ is retained in the second construction. The horizontal bars
indicate the point sets. The path may visit the points in a different order.}
\label{fig:overlap}
\end{figure}

\subsection{Removing one or two blocks}\label{sec:reduction}

Two configurations remain. A single minimal block $J$ now has
$\rk(\conf(J))=1$. Otherwise the minimal blocks are disjoint,
so there are exactly two by~\eqref{eq:packing}. Each must confine
an endpoint of any Hamiltonian path. Indeed, if all $|J|$ intervals
confined to $J$ were internal, their $2|J|$ path edges would use
all incidences at $J$, separating this proper block from the rest.
Set
$\heads=\{J\}$ in the first case and $\heads=\{J,K\}$ in the second.
We remove these blocks together with their confined vertices, solve
the smaller instance, and attach the removed pieces at the ends. Put
\[
 P'=P\setminus\bigcup_{J_b\in\heads} J_b,\qquad
 U'=U\setminus\bigcup_{J_b\in\heads}\conf(J_b),\qquad
 B'=B[U'\sqcup P'] .
\]
Disjoint blocks have disjoint confined families, so again
$|U'|=|P'|+1$. Write $N'(x)=N(x)\cap P'$ for $x\in U'$. A removed
piece can later be attached only to a vertex that sees its block, so
for a removed block $J_b\in\heads$ define
\[
 Y_{J_b}=\{x\in U':N(x)\cap J_b\ne\varnothing\}.
\]
Here the neighborhood is taken in $B$, since in $B'$ no vertex has a
neighbor in a removed block. These are the possible attachment
vertices for the path covering $J_b\sqcup\conf(J_b)$.

The reduced graph inherits the counting bound. If $P'\ne\varnothing$,
the set $P\setminus P'$ is proper and already confines the
$|P\setminus P'|$ removed vertices, so by~\eqref{eq:capacity} it
confines no vertex of $U'$. Thus each $N'(x)$ is nonempty, and it
remains consecutive in the induced order. More generally,
applying~\eqref{eq:capacity} to $(P\setminus P')\cup D'$ gives
\begin{equation}\label{eq:inherited}
 |\{x\in U':N'(x)\subseteq D'\}|\le |D'|
 \quad\text{for all } D'\subsetneq P'.
\end{equation}
since the set on the left and all removed vertices are confined to
this union and form disjoint families.

\subsubsection{Updating the endpoint sets}\label{sec:update}
Think of the reduced path as having two ends to fill. Each removed
block needs one of these ends for its attachment. If we remove just
one block, the other end of the reduced path becomes an endpoint of
the whole path, and it must form an admissible pair with some original
endpoint inside the removed block. This is the reason for the
existential choice in~\eqref{eq:update}.

For one removed block, put $S_1'=Y_J$ and
\begin{equation}\label{eq:update}
 S_2'=\{v\in U':\text{some }u\in\conf(J)
                \text{ forms an admissible pair with }v\}.
\end{equation}
Here the order of $u,v$ is immaterial; for instance, a
representative of $S_2$ in $\conf(J)$ allows a representative of $S_1$
in $U'$. The update needs no choice of an endpoint in $\conf(J)$, and
it records the rank exactly: for every $A\subseteq U'$,
\begin{equation}\label{eq:one}
 \rk(A\cup\conf(J))=1+\ind{A\cap S_2'\ne\varnothing}.
\end{equation}
Indeed $\conf(J)$ has rank one. If the union has rank two, take any
candidate $x\in\conf(J)$. Lemma~\ref{lem:select} applied to $\{x\}$
and $A\cup\conf(J)$ extends $x$ to an admissible pair, whose other
member must lie in $A$ and hence in $A\cap S_2'$. The converse follows
from~\eqref{eq:update}.

For two removed blocks, both ends of the reduced path are used for
attachment, and we put $S_1'=Y_J$ and $S_2'=Y_K$. The original
endpoints can be chosen one in each of $\conf(J)$ and $\conf(K)$
by~\eqref{eq:packing} and Lemma~\ref{lem:select}. Since
Corollary~\ref{cor:strict}(a) can start the path on a removed block at
any of its confined vertices, this choice does not restrict which
vertices of $Y_J,Y_K$ can be used for attachment.

\subsubsection{Reassembling a path}\label{sec:join}
We now show how a path of the reduced instance extends to $B$.
Suppose $P'\ne\varnothing$ and a Hamiltonian path in $B'$ with an
admissible pair for $S_1',S_2'$ has been found. By admissibility one
of its orientations starts at $y\in S_1'$ and ends at $y'\in S_2'$;
fix this orientation.

The vertex $y$ sees a point of $J$ and a point outside $J$, so its
consecutive neighborhood contains an extreme point $q_J$ of $J$. With
one removed block, choose $a\in\conf(J)$ forming an admissible pair
with $y'$, as~\eqref{eq:update} allows. With two blocks, choose an
admissible pair $a\in\conf(J)$, $b\in\conf(K)$ as above. In either
case Lemma~\ref{lem:min} and Corollary~\ref{cor:strict}(a) yield a
path from $a$ to $q_J$ covering $\conf(J)\sqcup J$, and we append the
edge $q_Jy$ and the path from $y$ to $y'$. With two blocks, $y'$ sees
an extreme point $q_K$ of $K$ by the same argument, and we append
$y'q_K$ and the reverse of a spanning path from $b$ to $q_K$ on
$\conf(K)\sqcup K$. The vertex sets of the pieces are disjoint and
together exhaust $V(B)$.

If $P'=\varnothing$, there were two blocks, because each block is
proper. The sole remaining vertex $x$ must see both blocks: its
neighborhood is nonempty, and if it saw only $J$, it would enlarge
$\conf(J)$ beyond $|J|$, and similarly for $K$. Choosing the two
extreme points as above, we join the two local paths through
$q_J,x,q_K$, and no recursive call is needed.

\subsection{Preserving the cut bound}\label{sec:preserve}

To apply induction we must show that the reduced instance
satisfies~\eqref{eq:rank} for the new candidate sets. Assume that
$P'\ne\varnothing$ and let $\rk'=\rk_{S_1',S_2'}$. For any
$Z'\subseteq V(B')$ put
\[
 A=U'\setminus Z',\qquad D=Z'\cap P',\qquad
 \operatorname{def}(Z')=\cc(B'-Z')-|Z'|+1.
\]
The required bound is $\operatorname{def}(Z')\le\rk'(A)$. We prove it
in two steps. A deletion set of $B'$ lifts to one of $B$, and this
gives a bound that counts each role with a surviving candidate
separately (Lemma~\ref{lem:lift}). This count can exceed the rank only
when both roles have the same single candidate, and that case needs a
separate argument (Lemma~\ref{lem:distinct}).

\begin{lemma}[Lifting a deletion set]\label{lem:lift}
Every $Z'\subseteq V(B')$ satisfies
\begin{equation}\label{eq:weak}
 \operatorname{def}(Z')\le
 \ind{A\cap S_1'\ne\varnothing}+\ind{A\cap S_2'\ne\varnothing}.
\end{equation}
\end{lemma}
\begin{proof}
We lift $Z'$ to $B$, deleting a removed block exactly when some
surviving vertex could attach to it. Define
\[
 Z=Z'\cup\bigcup_{\substack{J_b\in\heads\\ A\cap Y_{J_b}\ne\varnothing}}J_b.
\]
No vertex of any $\conf(J_b)$ is deleted, and we compare $B-Z$ with
$B'-Z'$ block by block. If $A\cap Y_{J_b}\ne\varnothing$, the points of
$J_b$ are deleted and the $|J_b|$ vertices of $\conf(J_b)$ become
isolated, which adds $|J_b|$ both to the deletion count and to the
number of components. If $A\cap Y_{J_b}=\varnothing$, all points of
$J_b$ are retained. No vertex of $A$ sees $J_b$, and neither does any
vertex confined to a different removed block, so the subgraph on
$J_b\sqcup\conf(J_b)$ has no surviving edge to the outside. This adds
at least one component without increasing the deletion count. In
neither case are two components of $B'-Z'$ joined. Let $\gamma$ be the
number of blocks in the second case. Then~\eqref{eq:rank} for $B$
gives
\[
 \operatorname{def}(Z')+\gamma
 \le \cc(B-Z)-|Z|+1
 \le \rk\left(A\cup\bigcup_{J_b\in\heads}\conf(J_b)\right).
\]
It remains to evaluate both sides. For one block the last term is
$1+\ind{A\cap S_2'\ne\varnothing}$ by~\eqref{eq:one}, and
$\gamma=1-\ind{A\cap S_1'\ne\varnothing}$. For two blocks the last
term is at most two, and $\gamma$ is two minus the sum of the two
indicators in~\eqref{eq:weak}. Subtracting $\gamma$ gives the asserted
bound in both cases.
\end{proof}

\subsubsection{When both roles have the same sole representative}\label{sec:collision}

A single surviving vertex can be the sole candidate for both roles.
Lemma~\ref{lem:lift} then counts two roles although only one can be
filled. We show that in this case $\operatorname{def}(Z')\le1$.
The argument deletes the common candidate as
well and then restores a carefully chosen group of deleted points.

\begin{lemma}[Distinct representatives]\label{lem:distinct}
Every $Z'\subseteq V(B')$ satisfies $\operatorname{def}(Z')\le \rk'(A)$.
\end{lemma}
\begin{proof}
The bound of Lemma~\ref{lem:lift} counts the roles that still have a
candidate. This equals the number of roles that can be filled
simultaneously, except when
\begin{equation}\label{eq:unique}
 A\cap S_1'=A\cap S_2'=\{x\}.
\end{equation}
Indeed, if two nonempty candidate sets have at least two elements in
their union, we can always choose distinct representatives.
In~\eqref{eq:unique} the rank is one, so the only possible violation
is $\operatorname{def}(Z')=2$. Assume this for a contradiction.

\paragraph{Plan of the proof.}
Delete $x$ as well. With no candidate left, Lemma~\ref{lem:lift}
forces the number of components to be strictly smaller than the number
of deletions, and we will see that the difference is exactly one, with
$x$ isolated. We then restore a group of deleted points next to $x$,
saving more deletions than we lose components. Restoring points does
not bring back a candidate, so this violates Lemma~\ref{lem:lift}.

\proofstep{The common vertex must be isolated}
Put $Z_0=Z'\cup\{x\}$. By Lemma~\ref{lem:lift},
$\operatorname{def}(Z_0)\le0$. Since deleting $x$ increases the
deletion count by one, the component count must drop by at least one,
which is possible only if $x$ was isolated; then exactly one
component disappears. Thus
\begin{equation}\label{eq:isolate}
 \varnothing\ne N'(x)\subseteq D,\qquad \operatorname{def}(Z_0)=0 .
\end{equation}
Here $N'(x)\ne\varnothing$ follows from~\eqref{eq:inherited}
with $D'=\varnothing$.

\proofstep{Some point survives}
We exclude the extreme case in which all points are deleted. If
$D=P'$, all $|A|$ surviving vertices are isolated, and since
$|U'|=|P'|+1$, we would have
\[
 2=\operatorname{def}(Z')=|A|-(|P'|+|U'|-|A|)+1
   =2|A|-2|P'|.
\]
Hence $A=U'$. By~\eqref{eq:unique} the only member of $Y_J$ is $x$,
and in the two-block case the only member of $Y_K$ is also $x$. Thus
the $|P'|$ vertices of $U'\setminus\{x\}$ have their original
neighborhoods inside $P'$, and by~\eqref{eq:capacity} $P'$ is an
equality set of $B$. With one block this contradicts the fact that
every equality set contains $J$; with two blocks it gives three
pairwise disjoint equality sets $J,K,P'$, contradicting
\eqref{eq:packing}. Therefore $D\subsetneq P'$.

\proofstep{Selecting points to restore}
We look for deleted points near $x$ that confine too few surviving
vertices. Let
\[
 A_0=\{v\in A\setminus\{x\}:N'(v)\subseteq D\}.
\]
These are precisely the isolated $U'$-vertices in $B'-Z_0$. Group the deleted points by the auxiliary induced graph
$B'[D\sqcup A_0]$: for a component of it, write $D_\star$ for its point
set and $V_\star$ for its vertex set on the $U'$ side. Every component
has a point, because each $N'(v)$ is nonempty, and components
consisting of one isolated point are included. Every vertex
$v\in V_\star$ has $N'(v)\subseteq D_\star$, so
$|V_\star|\le|D_\star|$ by~\eqref{eq:inherited}.

Some component next to $x$ satisfies this inequality strictly.
Consider all components whose point sets meet $N'(x)$; there is at
least one by~\eqref{eq:isolate}. If each satisfied
$|V_\star|=|D_\star|$, let $D'$ be the union of their point sets. Their
vertex sets would supply $|D'|$ distinct vertices confined to $D'$,
and $x$ would be one more, since we included every component meeting
$N'(x)$. This contradicts~\eqref{eq:inherited}, as
$D'\subseteq D\subsetneq P'$. Fix a component for which
\begin{equation}\label{eq:deficit}
 D_\star\cap N'(x)\ne\varnothing,\qquad |V_\star|\le |D_\star|-1 .
\end{equation}
Only an intersection with $N'(x)$ is needed; the other neighbors of
$x$ need not lie in $D_\star$.

\proofstep{Restoration can reach only one component containing points}
We now check that restoring $D_\star$ merges few components. Work in
the original point order. Every vertex of $A\setminus\{x\}$ avoids $J$,
since $S_1'=Y_J$ and $x$ is its sole surviving member. In particular
no interval in $V_\star$ crosses $J$, so connectivity places $D_\star$
entirely on one side of $J$, say the right.

Moreover, no surviving point lies between $J$ and the last point of
$D_\star$. To see this, take the union of $N(x)$ and the original
neighborhoods of all vertices in $V_\star$. This union is an interval,
because the auxiliary component is connected and $x$ sees a point of
$D_\star$; it meets $J$ and covers $D_\star$, even if the component is
a single point. Yet it contains no surviving point, since
$N'(x)\subseteq D$ and $N'(v)\subseteq D$ for every $v\in V_\star$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.69cm]
\fill[navy!10] (0,-.36) rectangle (1.8,.36);
\fill[rust!11] (4.12,-.36) rectangle (6.34,.36);
\draw[gray] (-1,0)--(10.35,0);
\foreach \i in {-.9,7.4,8.6,9.8}{\fill[teal] (\i,0) circle (2.5pt);}
\foreach \i in {2.5,3.5,4.5,5.3,6.1}{
  \draw[rust,thick,fill=white] (\i,0) circle (2.4pt);
}
\foreach \i in {.35,1,1.6}{\fill[navy] (\i,0) circle (2.1pt);}
\node[below,navy] at (.9,-.39) {$J$};
\node[below,rust] at (5.22,-.39) {$D_\star$};
\node[below,teal] at (7.4,-.39) {$p^*$};
\draw[navy,very thick] (1,1.04)--(5.3,1.04);
\node[left,navy] at (1,1.04) {$N(x)$};
\draw[teal,very thick] (4.5,2)--(8.6,2);
\draw[teal,very thick] (6.1,2.66)--(9.8,2.66);
\node[left,teal] at (4.5,2) {$N(v_1)$};
\node[left,teal] at (6.1,2.66) {$N(v_2)$};
\draw[teal,densely dashed] (7.4,.18)--(7.4,3);
\end{tikzpicture}
\caption{Restoring the points of $D_\star$ in Lemma~\ref{lem:distinct}.
Open circles represent points of $D$, and green dots are surviving
points. The two example vertices $v_1,v_2$ avoid $J$ and meet both
$D_\star$ and the surviving points. Both see $p^*$ and thus already belong
to the same component before restoration.}
\label{fig:restore}
\end{figure}

Consequently, a surviving interval that meets $D_\star$ and a
surviving point must reach past $D_\star$ to the right, since it avoids
$J$. All such intervals see the first surviving point $p^*$ on the
right and hence already lie in one component
(Figure~\ref{fig:restore}). The only other components touched by the
restoration are isolated interval vertices, and by the definition of
the auxiliary component these are exactly the vertices of $V_\star$.

\proofstep{The contradiction}
Restore $D_\star$ by setting $Z_1=Z_0\setminus D_\star$. At most
$|V_\star|+1$ components are touched, and at least one component
contains the restored points, so we lose at most $|V_\star|$
components while saving $|D_\star|$ deletions. By~\eqref{eq:isolate}
and~\eqref{eq:deficit},
\[
 \operatorname{def}(Z_1)
 \ge \operatorname{def}(Z_0)+|D_\star|-|V_\star|\ge1.
\]
But the surviving interval vertices are still those of
$A\setminus\{x\}$, which contain no candidate, so Lemma~\ref{lem:lift}
gives $\operatorname{def}(Z_1)\le0$, a contradiction.
\end{proof}

We can now assemble the induction.

\begin{proof}[Completion of the proof of Theorem~\ref{th:sets}]
Induct on $m$. If $m=1$, connectivity forces both vertices of $U$
to see the sole point, and $\rk(U)=2$ makes their pair admissible.
For $m>1$, Section~\ref{sec:minima} gives a direct construction if
there is no minimal equality set, if the unique one has rank two
on its confined family, or if two minimal sets intersect.
All remaining cases are covered by Section~\ref{sec:reduction}.
If no point remains the construction in Section~\ref{sec:join} is
complete. Otherwise Lemma~\ref{lem:distinct} gives~\eqref{eq:rank}
for the smaller convex instance. Since $1\le |P'|<m$, induction
provides its path. Section~\ref{sec:join} extends that path to all of
$B$ with the required endpoints. The necessity was proved in
Section~\ref{sec:elementary}.
\end{proof}

\section{Constructing Hamiltonian paths in convex bipartite graphs}\label{sec:algorithm}

\subsection{Prescribing zero, one, or two endpoints}

The next consequence removes both the size restriction and the
restriction on the side of the prescribed vertices. In this subsection
write $B_0=(U_0\sqcup P_0,E_0)$ with $n=|V(B_0)|\ge2$.
The supplied order is on $P_0$. Let $F_0\subseteq V(B_0)$ be the set
of vertices required to be endpoints, with $|F_0|\le2$.

\begin{corollary}\label{cor:general}
A convex bipartite graph $B_0$ has a Hamiltonian path whose endpoint
set contains $F_0$ if and only if
\begin{equation}\label{eq:general}
 \cc(B_0-Z_0)\le |Z_0|+1-|F_0\cap Z_0|
 \quad\text{for every } Z_0\subseteq V(B_0).
\end{equation}
\end{corollary}

\begin{proof}
Necessity follows by cutting the path as in
Section~\ref{sec:elementary}. Assume~\eqref{eq:general}.
Taking $Z_0=\varnothing$ shows that $B_0$ is connected. Since
$n\ge2$, both sides are nonempty and no vertex is isolated.
Put $m=|P_0|$ and $\tau_0=m+1-|U_0|$. Deleting $U_0$ leaves $m$
isolated points, and deleting $P_0$ leaves $|U_0|$ isolated vertices.
Substituting these two sets gives
\[
 |F_0\cap P_0|\le \tau_0,\qquad |F_0\cap U_0|\le 2-\tau_0.
\]
In particular $0\le \tau_0\le2$.

Add a set $U_{\rm new}$ of $\tau_0$ new vertices on the $U_0$ side. For each
$p\in F_0\cap P_0$, use one distinct new vertex adjacent only to $p$.
Make each remaining new vertex adjacent to all of $P_0$.
Denote the resulting graph by $\widehat B$, its enlarged side by
$\widehat U$, and put $\widehat F=U_{\rm new}\cup(F_0\cap U_0)$.
The graph remains convex on $P_0$, $|\widehat U|=m+1$, and
$|\widehat F|\le2$. A path in $B_0$ meeting the prescriptions extends
to one in $\widehat B$ by attaching the new leaves at their prescribed
points and the other new vertices at the other point endpoints.
To count the point endpoints, let $\tau$ be their number. Each path edge
contributes one to the degree sum on each side. The two sums are
$2m-\tau$ and $2|U_0|-(2-\tau)$, so equating them gives $\tau=\tau_0$.
Conversely, deleting the new endpoints of a spanning path satisfying
$\widehat F$ gives a spanning path satisfying $F_0$. At least two old
vertices remain, and each deleted leaf exposes its prescribed neighbor.

If $\widehat F$ contains two vertices, take their singleton sets as
the two candidate sets. If it contains one vertex, take its singleton
and $\widehat U$. If it is empty, use $\widehat U$ twice.
For any deletion set $\widehat Z$, let
$\widehat A=\widehat U\setminus\widehat Z$ and let $\widehat\rho$
be the candidate rank. When there are two prescribed vertices, the number of surviving
ones is already at most $|\widehat A|$. With one prescription, a
surviving prescribed vertex can be paired with any second survivor.
If that prescribed vertex is lost, only the unrestricted role remains.
With no prescription, we can use any two distinct survivors. In all cases,
\[
 \widehat\rho(\widehat A)
 =\min\{|\widehat A|,\ 2-|\widehat F\cap\widehat Z|\}.
\]
We verify the two upper bounds on $\cc(\widehat B-\widehat Z)$
that result from taking this minimum.

First write $D_0=\widehat Z\cap P_0$. The bound corresponding to
$|\widehat A|$ is $|\widehat Z|-1+|\widehat A|=m+|D_0|$.
If $|\widehat A|\ge 2-|\widehat F\cap\widehat Z|$, it suffices
to prove the second bound below. Otherwise $|\widehat A|\le1$.
For $D_0\ne\varnothing$ there are at most
$m-|D_0|+1\le m+|D_0|$ surviving vertices. For $D_0=\varnothing$,
every surviving vertex on the enlarged side has a point neighbor,
so every component contains a point and there are at most $m$
components. This settles the case of the smaller first bound.

For the second bound let $Z_0=\widehat Z\cap V(B_0)$. We need
\[
 \cc(\widehat B-\widehat Z)\le
 |\widehat Z|+1-|\widehat F\cap\widehat Z|
 =|Z_0|+1-|F_0\cap U_0\cap Z_0|,
\]
where each deleted new vertex cancels because it was prescribed.
If any point survives, a surviving new vertex adjacent to all points
cannot increase the component count. A surviving new leaf can increase
it only if its neighbor was deleted. There are at most
$|F_0\cap P_0\cap Z_0|$ such leaves. Adding this number to the
bound in~\eqref{eq:general} gives exactly the required upper bound.
If no point survives, there are at most $m+1$ components and the
right side is at least $m+1$. Thus~\eqref{eq:rank} holds in
$\widehat B$. Apply Theorem~\ref{th:sets} and delete the new endpoints.
\end{proof}

For instance, if the two sides have equal size and only a vertex on
the unordered side is prescribed, one new vertex adjacent to all
points supplies the other endpoint. Removing it exposes the endpoint
on the ordered side without guessing that point. For $F_0=\varnothing$,
Corollary~\ref{cor:general} reads $\cc(B_0-Z_0)\le |Z_0|+1$ for all
$Z_0$.

It remains to prove the toughness formulation in
Theorem~\ref{main:criterion}. Closing a path through a new vertex
turns it into a cycle, and conversely the deletion bounds can be read
off from 1-toughness of the enlarged graph.

\begin{proof}[Proof of Theorem~\ref{main:criterion}]
The deletion criterion is Corollary~\ref{cor:general}.
Let $F=\{s,t\}$ and let $B^+$ be obtained from $B$ by adding a vertex
$w$ adjacent exactly to $s$ and $t$. A witnessing path closes through
$w$ to a Hamiltonian cycle, so $B^+$ is 1-tough~\cite{Chvatal}.
Conversely, suppose that $B^+$ is 1-tough. For every nonempty deletion
set $Z_+$ the bound $\cc(B^+-Z_+)\le|Z_+|$ then holds even when at most
one component survives. Let $Z\subseteq V(B)$. If neither endpoint
belongs to $Z$, delete $Z\cup\{w\}$ to obtain $\cc(B-Z)\le|Z|+1$. If
exactly one endpoint is deleted, delete just $Z$. The vertex $w$ lies
in the component of the surviving endpoint and joins no two components
of $B-Z$, so $\cc(B-Z)\le|Z|$. If both are deleted, $w$ is an additional
isolated vertex, so $\cc(B-Z)+1\le|Z|$. In all cases
$\cc(B-Z)\le 1+|Z\setminus F|$, and Corollary~\ref{cor:general} gives the path.
\end{proof}

\subsection{A single chain of reductions}

\begin{theorem}\label{th:time}
Given a convex order, the problem in Theorem~\ref{th:sets} can be
decided and a witnessing path constructed in $O(m^4)$ time. The
problem in Corollary~\ref{cor:general} takes $O(n^4)$ time on $n$
vertices.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{th:sets} gives a decision algorithm without
enumerating the deletion sets in~\eqref{eq:rank}. We describe the tests
also for inputs that fail this condition.

\proofstep{Control flow}
At a call, use $U,P,S_1,S_2$ for its current data. All confined sets
refer to the current point order. Use the following steps in order.
\begin{enumerate}
\item Reject if some $x\in U$ has an empty neighborhood or if $\rk(U)<2$.
Check $|\conf(D)|\le |D|$ for all proper $D\subsetneq P$ as explained
below, rejecting a violation. Record the minimal equality sets
$\eql$. Reject if there are more than two or if some $J\in\eql$
has $\rk(\conf(J))=0$.
\item If $\eql$ is empty, choose any admissible pair in $U$.
If $\eql=\{J\}$ and $\rk(\conf(J))=2$, choose one in $\conf(J)$.
Lemma~\ref{lem:base} justifies both choices. Return the path given by
Corollary~\ref{cor:strict}(b).
In particular, with one point the only proper subset is empty,
so the first alternative handles that base case.
\item If $\eql$ consists of two intersecting blocks, use
Lemma~\ref{lem:overlap} to choose the ends and return its path.
If two disjoint blocks remain, find and save an admissible pair
across their confined families, rejecting if none exists.
\item The remaining configurations are a single block of rank one
and two disjoint blocks. Remove the blocks and their confined
vertices as in Section~\ref{sec:reduction}. If $P'$ is empty,
return the path joined through the sole remaining vertex
as in Section~\ref{sec:join}.
\item Form $S_1',S_2'$ by Section~\ref{sec:update}. Make one recursive
call on $B'$ with these sets. Propagate a rejection. On success
orient the returned path by checking both endpoint memberships. For example, with $S_1'=\{u,v\}$
and $S_2'=\{u\}$ a path returned from $u$ to $v$ must be reversed.
For one block select a compatible original endpoint
by~\eqref{eq:update}. For two blocks use the saved pair.
Attach the removed pieces as in Section~\ref{sec:join} and return
the resulting path.
\end{enumerate}
Any failed selection, matching, or attachment in these steps is
a rejection.

The algorithm accepts only by producing a path. If a path exists,
necessity gives~\eqref{eq:rank}. The structural lemmas ensure that
none of the rejection tests can fail on such an instance, and
Lemma~\ref{lem:distinct} ensures the same at the next call. Induction
therefore excludes false rejections. This argument does not assume
that the algorithm can test~\eqref{eq:rank} in advance.

\proofstep{Running time}
Suppose the current instance has $h$ points and $h+1$ intervals.
Once empty neighborhoods have been rejected, it suffices to check
$|\conf(D)|\le|D|$ on the $O(h^2)$ proper blocks $D$. Indeed, a proper
subset is a disjoint union of maximal blocks, and each confined vertex
is confined to one of them. Likewise, an equality block containing no
smaller equality block is inclusion-minimal among all equality sets by
the block argument in Lemma~\ref{lem:min}, which uses only the
inequalities~\eqref{eq:capacity}. Count confined vertices by a scan for each block in $O(h^3)$ total time.
Visit nonempty proper blocks in increasing order of length, recording
an equality block only if it contains no previously recorded block.
Every nonminimal equality block contains a minimal one, so this
lists precisely $\eql$. Reject on recording a third block. Thus each
visit checks containment against at most two blocks. The rank $\rk(X)$
of a set is the largest number of roles that distinct members of $X$
can fill, so it is found in $O(h^2)$ time by trying all pairs. The same
search implements Lemma~\ref{lem:select}. The sets $Y_{J_b}$, the
update~\eqref{eq:update} and the restriction of the neighborhoods to
the remaining points take $O(h^2)$ time. Thus a call does $O(h^3)$
work apart from constructing its pieces.

The pieces come from Corollary~\ref{cor:strict}, whose proof is
constructive. In Lemma~\ref{lem:gap} on $h'$ points there are $2h'$
copies, $2h'$ slots and $O(h'^2)$ eligible pairs. A perfect matching is
found by repeated augmenting paths in $O(h'^3)$ time. The merging step
performs at most $h'-1$ exchanges, and recomputing the components of a
graph with $O(h')$ edges after each exchange takes $O(h')$ time.
The point sets of all pieces built during the run are disjoint, except
that the two pieces of Lemma~\ref{lem:overlap} share one point.
Hence all pieces together cost $O(m^3)$ time. Each reduction removes
at least one point, so there are at most $m$ nested calls, and the
total time is $O(m\cdot m^3)=O(m^4)$.

The transformation in Corollary~\ref{cor:general} introduces at most
two vertices. First reject if either side is empty, if $\tau_0$ falls
outside $[0,2]$, or if either bound on the prescribed endpoints
derived by deleting one side fails. Each rejection follows from
the necessity of~\eqref{eq:general}. Afterwards $m\le n$. If the graph is given
by adjacency lists, the two extreme neighbors of every interval are
found in $O(n^2)$ time.
\end{proof}

Theorem~\ref{th:time} proves Theorem~\ref{main:convex}.

\section{Interval graphs as convex bipartite graphs}\label{sec:iv}
\subsection{Representing edges by copies of coordinates}

This section translates paths in an interval graph into paths in
convex bipartite graphs, so that the tools of the previous sections
apply. The idea is to insert, between each successive pair of vertices
of a path, a point on the line shared by the two intervals. The
resulting sequence alternates between original vertices and points,
and we call it an \emph{alternating path}. Two edges may use the same
location on the line, yet the alternating path must visit a different
point vertex at each step. We therefore separate the choice of a
coordinate from the number of copies placed there.

Let $G=(V,E_G)$ be the intersection graph of a given family of closed
intervals $I_v=[\ell_v,r_v]$, with $n=|V|\ge2$. Distinct vertices are
adjacent precisely when their intervals meet. Equal intervals are
allowed. Write
\[
 C=\{r_v:v\in V\},\qquad \trace(v)=C\cap I_v,\qquad
 V_c=\{v\in V:c\in I_v\}\quad(c\in C).
\]
The set $C$ has one element per distinct right endpoint, and it
suffices to place points there. The \emph{trace} $\trace(v)$ is a
nonempty block of $C$ in increasing order, and each $V_c$ is a clique.
If $I_u$ and $I_v$ meet, then $\max\{\ell_u,\ell_v\}\le\min\{r_u,r_v\}$,
so both intervals contain the smaller right endpoint. Consequently
every edge belongs to at least one of the cliques $V_c$.

Copies of coordinates are described by a vector of multiplicities.
For a vector $z\in\mathbb Z_{\ge0}^{C}$ put
$z(\Gamma)=\sum_{c\in \Gamma}z_c$ for $\Gamma\subseteq C$. A \emph{placement}
creates $z_c$ distinct point vertices $P_c=\{(c,i):1\le i\le z_c\}$
at coordinate $c$. Let $P(z)=\bigcup_{c\in C}P_c$ and write
$\coord((c,i))=c$. Each point in $P_c$ has neighborhood exactly $V_c$
in the bipartite graph $B_z$ with parts $V$ and $P(z)$.
Order point copies by increasing coordinate and then by index. The
point neighbors of each vertex in $V$ are then consecutive, so $B_z$ is
convex on $P(z)$. There are at most $n$ coordinates, and the number of
copies at each of them is the decision variable.

For instance, take $I_s=I_a=[1,1]$, $I_b=[1,2]$ and $I_t=[2,2]$.
The path $s,a,b,t$ uses coordinate $1$ twice, once for $sa$ and
once for $ab$. Its alternating representation is
\[
 s,\ (1,1),\ a,\ (1,2),\ b,\ (2,1),\ t .
\]
Here $(1,2)$ denotes the second copy at coordinate $1$. We return
to these four intervals in the cut test below. The next lemma says
that this translation loses nothing: Hamiltonian paths of $G$
correspond to Hamiltonian paths of the graphs $B_z$ with $n-1$ copies.

\begin{lemma}[Point placements]\label{lem:placement}
For any $S_1,S_2\subseteq V$, the graph $G$ has a Hamiltonian path with
distinct ends in $S_1,S_2$ if and only if some placement with $z(C)=n-1$
gives such a path in $B_z$.
\end{lemma}
\begin{proof}
Write a witnessing path as $v_1,\ldots,v_n$. For $1\le i<n$ let
$c_i=\min\{r_{v_i},r_{v_{i+1}}\}$, put $z_c=|\{i:c_i=c\}|$, and assign
a different copy of $c$ to every occurrence of $c$ in this list. The
$i$th assigned copy is adjacent to $v_i$ and $v_{i+1}$, so inserting
the copies into their edges gives an alternating path with the same
endpoints that visits all $n-1$ points exactly once. The order of the
copies on the path can differ from their convex order.
Conversely, an alternating Hamiltonian path between vertices of $V$
has one point between any two successive original vertices, and both
of these vertices belong to $V_c$ for the coordinate $c$ of that point.
Suppressing every point therefore gives a path in $G$ with the same
sequence of original vertices and hence the prescribed endpoint roles.
\end{proof}

\subsection{A cut condition on the original vertices and coordinates}
Combining Lemma~\ref{lem:placement} with Theorem~\ref{th:sets} gives a
characterization by deletion sets of $B_z$. We now restate it on $G$
itself. A deletion set of $B_z$ deletes some original vertices and
some copies, and the effect of deleting all copies at a coordinate is
to remove the edges that use only that coordinate. For
$\Delta\subseteq C$, define $G_\Delta$ on the full vertex set $V$ by
\[
 uv\in E(G_\Delta)
 \quad\Longleftrightarrow\quad
 u\ne v\ \text{ and }\ (\trace(u)\cap \trace(v))\setminus\Delta\ne\varnothing .
\]
In particular $G_\varnothing=G$. For $X\subseteq V$ put
$\iso(X)=\{c\in C:V_c\subseteq X\}$; a copy at coordinate $c$ becomes
isolated after deleting $X$ exactly when $c\in\iso(X)$, and the
definition applies even when $z_c=0$. The rank $\rk_{S_1,S_2}$ is the
same two-role rank as in Theorem~\ref{th:sets}, now on $V$.

\begin{theorem}[Cuts and multiplicities]\label{th:ivcut}
The following conditions are equivalent.
\begin{enumerate}
\item[\rm(i)] The interval graph $G$ has a Hamiltonian path with distinct
ends in $S_1,S_2$.
\item[\rm(ii)] There is a vector $z\in\mathbb Z_{\ge0}^{C}$ with
$z(C)=n-1$ such that every $Z\subseteq V(B_z)$ satisfies
\[
 \cc(B_z-Z)\le |Z|-1+\rk_{S_1,S_2}(V\setminus Z).
\]
\item[\rm(iii)] There is a vector $z\in\mathbb Z_{\ge0}^{C}$ with
$z(C)=n-1$ such that for every $X\subseteq V$ and $\Delta\subseteq C$,
\begin{equation*}\tag{Mult}\label{eq:ivmulti}
 \cc(G_\Delta-X)+z(\iso(X)\setminus\Delta)
 \ \le\ |X|+z(\Delta)-1+\rk_{S_1,S_2}(V\setminus X).
\end{equation*}
\end{enumerate}
For distinct prescribed vertices $s,t$, take $S_1=\{s\},S_2=\{t\}$ and
$F=\{s,t\}$. The right side of~\eqref{eq:ivmulti} becomes
$1+|X\setminus F|+z(\Delta)$. In this case the three statements
are also equivalent to the existence of a placement of $n-1$ points
for which $B_z$ augmented by a new vertex adjacent exactly to $s,t$
is 1-tough.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:placement} and Theorem~\ref{th:sets} give
(i)$\Leftrightarrow$(ii), since the part sizes of $B_z$ are $n$ and
$n-1$. We prove (ii)$\Leftrightarrow$(iii) for each fixed $z$ by
comparing deletion sets of $B_z$ with pairs $(X,\Delta)$.

\proofstep{Deleting whole groups of copies}
Assume (ii). For $X,\Delta$ as in (iii), delete
$Z=X\cup\bigcup_{c\in\Delta}P_c$, which has size $|X|+z(\Delta)$. We
count the components of $B_z-Z$ in two kinds. A component without a
surviving original vertex is an isolated point at a coordinate
$c\notin\Delta$ with $V_c\subseteq X$, and there are exactly
$z(\iso(X)\setminus\Delta)$ of them. In the other components, two
original vertices are connected precisely when they are linked by a
sequence of shared coordinates outside $\Delta$ of positive
multiplicity: a bipartite path gives such a sequence, and each step of
a sequence lifts to a two-edge walk through a surviving copy, even if
the walk repeats a copy. Allowing coordinates with $z_c=0$ as well can
only join components, so the number of components containing an
original vertex is at least $\cc(G_\Delta-X)$. Substituting both counts
in (ii) proves~\eqref{eq:ivmulti}.

\proofstep{Allowing partial deletions}
Conversely, let $Z$ be any set of vertices of $B_z$ and put
\[
 X=Z\cap V,\qquad \Delta=\{c\in C:P_c\subseteq Z\}.
\]
This includes every coordinate with $z_c=0$, since then
$P_c=\varnothing$, and at every coordinate outside $\Delta$ at least
one copy survives. The preceding connectivity argument is therefore
exact, so precisely $\cc(G_\Delta-X)$ components contain original
vertices, while partial deletions leave at most
$z(\iso(X)\setminus\Delta)$ isolated copies. Since
$|X|+z(\Delta)\le |Z|$ and $V\setminus X=V\setminus Z$,
applying~\eqref{eq:ivmulti} proves (ii). The argument includes $X=V$
and $\Delta=C$.

Finally, for singleton candidate sets
$\rk_{S_1,S_2}(V\setminus X)=2-|X\cap F|$, which gives the stated form
of the right side, and Theorem~\ref{main:criterion} applied to $B_z$
gives the equivalent toughness condition.
\end{proof}

The two examples below show the condition at work. The first shows
that it can force the multiplicities, and the second shows why the
coordinates are needed at all.

\begin{example}[A forced multiplicity]\label{ex:forced}
Take $I_s=I_a=[1,1]$, $I_b=[1,2]$ and $I_t=[2,2]$, with prescribed
ends $s,t$. Then $V_1=\{s,a,b\}$ and $V_2=\{b,t\}$. With
$\Delta=\varnothing$, deleting either clique leaves a nonempty
connected graph. Putting $X=V_1$ in~\eqref{eq:ivmulti} gives
$1+z_1\le3$, and putting $X=V_2$ gives $1+z_2\le2$.
Since $z_1+z_2=3$, the only possible vector is $(2,1)$.
The sequence $s,(1,1),a,(1,2),b,(2,1),t$ realizes this placement.
Here $(c,i)$ denotes a copy, whereas $[c,i]$ would denote an interval.
\end{example}

\begin{example}[The choice of graph in the cut test]\label{ex:triangle}
Keep the graph of Example~\ref{ex:forced}, but now prescribe $s,a$
(Figure~\ref{fig:triangle}).
The graph is the triangle on $s,a,b$ with a leaf $t$ adjacent to $b$.
If $b$ survives, the surviving graph is connected; if $b$ is
deleted, at most two components remain and $1+|Z\setminus\{s,a\}|\ge2$.
Thus every endpoint cut inequality holds on $G$ itself. Nevertheless
there is no Hamiltonian $s$--$a$ path, since $t$ has degree one and
would have to be an endpoint.

The two choices below show how~\eqref{eq:ivmulti} detects the failure.
First take $X=V_1$ and $\Delta=\varnothing$. Only $t$ remains, and
$V_1$ contains both prescribed vertices, so $1+z_1\le 2$. Next take
$X=\varnothing$ and $\Delta=\{1\}$. The vertices $s,a$ are now
isolated, while $b,t$ are joined by coordinate 2, so $3\le 1+z_1$.
No value of $z_1$ is both at most one and at least two.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.84cm,
  ivnode/.style={circle,draw=navy,fill=white,inner sep=1pt,minimum size=17pt},
  ivset/.style={ivnode,draw=teal,fill=teal!12},
  ivedge/.style={line width=.85pt,navy}]
\foreach \ivoff/\ivtag in {0/l,6/r}{
  \begin{scope}[shift={(\ivoff,0)}]
    \node[ivset] (\ivtag a) at (0,0) {$a$};
    \node[ivset] (\ivtag s) at (1.25,1.1) {$s$};
    \node[ivnode] (\ivtag b) at (2.5,0) {$b$};
    \node[ivnode] (\ivtag t) at (4,0) {$t$};
    \draw[ivedge] (\ivtag b)--(\ivtag t);
  \end{scope}
}
\draw[rust,very thick] (la)--(lb) (lb)--(ls) (ls)--(la);
\node[font=\small] at (2,-.78) {$G$};
\node[font=\small] at (8,-.78) {$G_{\{1\}}$};
\end{tikzpicture}
\caption{The two shaded vertices are prescribed in Example~\ref{ex:triangle}.
Suppressing coordinate 1 removes all three triangle edges. The
resulting graph has three components, including both isolated ends.}
\label{fig:triangle}
\end{figure}

\subsection{A fixed convex graph for paths of arbitrary size}

For the maximum-weight problem we may leave vertices unused. Then
there is no need to guess multiplicities: a single generous supply of
point copies represents all possible paths simultaneously. Copies at a
common coordinate remain distinct vertices.

\begin{lemma}\label{lem:fixedgraph}
Given $G$ and distinct $s,t\in V$, one can construct a convex bipartite
graph $\widehat B$ on $3n-2$ vertices with interval side $V$ such
that, for every $X\subseteq V$ containing $s,t$, the following are
equivalent.
\begin{enumerate}
\item $G$ has an $s$--$t$ path with vertex set $X$.
\item $\widehat B$ has an $s$--$t$ path whose intersection with $V$
is exactly $X$.
\end{enumerate}
The correspondence preserves weights when all point copies have
weight zero.
\end{lemma}

\begin{proof}
Supply one copy of $r_v$ for each $v\in\{s,t\}$ and two for each
$v\in V\setminus\{s,t\}$. Label them by the supplying vertex and a
local index. All intervals containing the coordinate are adjacent to
each of its copies, regardless of its label. The order by coordinate
is convex, and the number of copies is $2+2(n-2)=2n-2$.

For a path in $G$, assign each edge to its incident vertex with the
smaller right endpoint, breaking ties by a fixed vertex order; both
intervals contain this right endpoint. No vertex receives more edges
than its degree on the path, which is at most its supply, so we can
insert distinct copies for all assigned edges. The result alternates
and has no repeated vertex. Conversely, every point on a path in
$\widehat B$ lies between two distinct intervals containing its
coordinate, so deleting all points gives a path in $G$ with exactly
the original interval vertices. These operations add or remove only
vertices of weight zero.
\end{proof}

A path using all $n$ interval vertices uses precisely $n-1$ of the
$2n-2$ supplied copies. For a Hamiltonian path the real difficulty is
thus the choice of these copies, which is why Sections~\ref{sec:recurrence}
and~\ref{sec:intervalalgorithm} work with multiplicities instead.

\section{Block decomposition of paths}\label{sec:recurrence}

The algorithms for interval graphs build a path piece by piece. To
see what a piece is, consider an alternating path from $a$ to $b$ and
split it just before an interval vertex $y$.
\[
 \underbrace{a,\ p_1,\ \ldots,\ p_h}_{\text{piece}}
 \,,\quad
 \underbrace{y,\ p_{h+1},\ \ldots,\ b}_{\text{remaining path}} .
\]
The piece has equally many intervals and points, the remaining path
has one more interval than points, and the only edge of the path
between the two parts is $p_h y$. We need a split for which the piece
can be constructed independently while that edge can still be
realized. Lemma~\ref{lem:initial} below finds such a split whenever a
direct strict Hall test fails.

In this section we treat the Hamiltonian problem on an interval graph.
We delete coordinates $\Delta$ and keep all intervals that still see a
coordinate. Lemma~\ref{lem:initial} is stated for an arbitrary convex
bipartite graph, and Section~\ref{sec:outer} reuses it for the weighted
problem, where individual points are deleted and intervals may be
omitted as well.

\subsection{Residual paths and feasible blocks}

During the decomposition some coordinates are used up, and the
remaining problem lives on the other coordinates. For a set
$\Delta\subseteq C$ of deleted coordinates define
\[
 C_\Delta=C\setminus\Delta,\qquad
 \trace_\Delta(v)=\trace(v)\cap C_\Delta,\qquad
 A_\Delta=\{v\in V:\trace_\Delta(v)\ne\varnothing\},\qquad
 n_\Delta=|A_\Delta|.
\]
We call $A_\Delta$ the active vertices. The graph $G_\Delta$ in
Theorem~\ref{th:ivcut} retains \emph{all} original vertices, including
those with empty trace. A residual path, in contrast, is a Hamiltonian
path in $G_\Delta[A_\Delta]$. For distinct $a,b\in A_\Delta$ let
$\pathok_\Delta(a,b)$ denote the existence of such a path with endpoints
$a,b$. By the same argument as in Lemma~\ref{lem:placement}, this is
equivalent to the existence of an alternating path using $n_\Delta-1$
copies from $C_\Delta$. For the forward implication, assign to each
edge any common surviving coordinate, which exists by the definition
of $G_\Delta$. The original smaller right endpoint may already have
been deleted.

We distinguish coordinates from copies. A vertex $v$ sees a
coordinate $c$ when $c\in \trace(v)$, even if no copy has yet been
placed there. For a placement $Q$, a point of $Q$ is adjacent to $v$ if
its coordinate belongs to $\trace(v)$, and $\SH(W,Q)$ always refers to
actual point copies, even if several of them share a coordinate. The
blocks and exit sets below, in contrast, consist of coordinates. For
instance, if $z_c=2$, the coordinate set $\{c\}$ has size one, while
the point set $P_c=\{(c,1),(c,2)\}$ has size two.

\paragraph{Direct completion.}
The simplest way to finish is to use Corollary~\ref{cor:strict}(b) on
all remaining vertices at once. Let $\dir_\Delta(a,b)$ be true if
there is a single placement $Q$
of $n_\Delta-1$ points on $C_\Delta$ for which both
\[
 \SH(A_\Delta\setminus\{a\},Q)
 \quad\text{and}\quad
 \SH(A_\Delta\setminus\{b\},Q)
\]
hold. This suffices for a residual path by
Corollary~\ref{cor:strict}(b), whereas two different placements, one
for each test, would not.

\paragraph{Removing a piece.}
Otherwise we remove a piece at one end. A piece uses up a block of
coordinates and all intervals that have no other coordinate left. For
a nonempty block $\Gamma$ in the \emph{induced} order on $C_\Delta$ put
\[
 \headset_\Delta(\Gamma)=\{v\in A_\Delta:\trace_\Delta(v)\subseteq \Gamma\},
 \qquad \Delta'=\Delta\cup \Gamma .
\]
Then $A_{\Delta'}=A_\Delta\setminus\headset_\Delta(\Gamma)$, since
an active vertex disappears exactly when its last available coordinate
is removed. We call $\Gamma$ \emph{feasible at $\Delta$} if, writing
$h=|\headset_\Delta(\Gamma)|$, we have $1\le h\le n_\Delta-2$ and there
exists a placement $Q_\Gamma$ of $h$ points on $\Gamma$ with
$\SH(\headset_\Delta(\Gamma),Q_\Gamma)$. The upper bound on $h$ leaves room
for two distinct endpoints of the next residual path.

Which coordinates can connect this piece to the remaining path?
For a feasible $\Gamma$, let $\outset_\Delta(\Gamma)$ be the set of
coordinates $c\in\Gamma$ such that some witnessing placement
$Q_\Gamma$ has $c$ as its smallest or as its largest coordinate.
Different members of $\outset_\Delta(\Gamma)$ may come from different
placements.
\begin{lemma}[Exit coordinates]\label{lem:exit}
Let $y\in A_{\Delta'}$ satisfy
$\trace(y)\cap\outset_\Delta(\Gamma)\ne\varnothing$, and let
$a\in\headset_\Delta(\Gamma)$. Then for some witnessing placement on
$\Gamma$ there is a spanning path of $\headset_\Delta(\Gamma)$ and
its copies that starts at $a$ and ends at a copy adjacent to $y$.
\end{lemma}
\begin{proof}
Choose $c\in\trace(y)\cap\outset_\Delta(\Gamma)$ and a witnessing
placement in which $c$ is the smallest coordinate, say. Its first copy
at $c$ is the first point in the convex order of this placement.
Corollary~\ref{cor:strict}(a) gives a spanning path from $a$ to that
copy. The vertex $y$ sees every copy at $c$. The case of a largest
coordinate is symmetric.
\end{proof}

\subsection{Why every successful path admits a decomposition}

We now show that every residual path can be decomposed in this way.
Read the decomposition from the endpoint $a$. Either we can finish the
whole path by the two strict Hall tests, or we construct an initial
piece and leave a smaller problem. In the latter case $\Gamma$
specifies the coordinates we give up, and $y$ is the first vertex of
the remaining path. Only the last coordinate of the piece has to be
visible to $y$, so the recurrence can ask for an exit coordinate
without storing the order of the vertices in the piece. One subtlety
is that the copies used by the piece form a block of copies, which
has to be enlarged to a block of coordinates, including coordinates
with no copies; this matters when multiplicities vanish.

The key observation is stated for an arbitrary path in a convex
bipartite graph, so that Section~\ref{sec:outer} can reuse it. It
concerns only the vertices on the given path; a point may be a
labeled copy of a coordinate or a selected vertex of a convex
bipartite graph. It says that if the strict Hall test fails after
deleting the last vertex, then an initial segment of the path is a
piece.

\begin{lemma}[An initial block on the path]\label{lem:initial}
Let an alternating path between distinct interval vertices $e$ and $f$
use interval vertices $X$
and points $Q$ in a convex bipartite graph. Suppose
$\SH(X\setminus\{f\},Q)$ fails. Then some nonempty proper block
$Y$ of $Q$ consists of the first $|Y|$ points in path order.
The vertices
\[
 F=\{x\in X:N_Q(x)\subseteq Y\}
\]
are exactly the immediate predecessors of these points on the path,
and $\SH(F,Y)$ holds. The vertex following the last of these points
sees both an extreme of $Y$ in convex order and a point outside $Y$
in $Q$.
\end{lemma}
\begin{proof}
Each vertex in $X\setminus\{f\}$ is followed on the path by a
distinct point of $Q$, so at most $|L|$ of these vertices are confined
to any $L\subseteq Q$. All vertices see a point, so the failure of the
strict test gives equality for some nonempty proper $Y$; choose such a
$Y$ minimal under inclusion.

We show that $Y$ is an initial segment. Equality means that the
predecessor of every point of $Y$ is confined to $Y$. Unless this
predecessor is $e$, the point just before it on the path is one of
its neighbors and therefore also belongs to $Y$. Working backwards
shows that $Y$ consists of the first $|Y|$ points in path order. In
particular $f$ sees the last point of the path, which lies outside
$Y$, so $f$ is not confined to $Y$, which proves the description of $F$. Minimality gives the
strict inequalities on every nonempty proper subset of $Y$, as
required for $\SH(F,Y)$.

It remains to see that $Y$ is a block in the convex order and that
the next vertex attaches at an extreme. Each member of $F$ has all its
neighbors in $Q$ within one maximal block of $Y$. If there were several
blocks, each would confine strictly fewer vertices than its size by
minimality, contradicting $|F|=|Y|$. Finally, the next vertex sees the
last point of the initial segment and the next point outside it, so
consecutiveness forces it to see an extreme of the block.
\end{proof}

With Lemma~\ref{lem:initial} we can state the recurrence for residual
paths. It either finishes directly or removes a feasible block at one
end and continues from a vertex that sees an exit coordinate.

\begin{lemma}[Endpoint recurrence]\label{lem:rec}
For distinct $a,b\in A_\Delta$, the predicate $\pathok_\Delta(a,b)$
is true if and only if $\dir_\Delta(a,b)$ holds or, after possibly
interchanging $a,b$, there is a block $\Gamma$ feasible at $\Delta$
such that, with $\Delta'=\Delta\cup \Gamma$,
\begin{equation}\label{eq:rec}
\begin{gathered}
 a\in\headset_\Delta(\Gamma),\qquad b\in A_{\Delta'},\\
 \exists\,y\in A_{\Delta'}\setminus\{b\}\quad
 \trace(y)\cap\outset_\Delta(\Gamma)\ne\varnothing
 \quad\text{and}\quad \pathok_{\Delta'}(y,b).
\end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
\proofstep{Sufficiency}
The direct case was discussed above. In the case~\eqref{eq:rec},
Lemma~\ref{lem:exit} gives a path starting at $a$ and ending at a copy
adjacent to $y$. We append the edge to $y$ and a witnessing alternating
path from $y$ to $b$. The two vertex families partition $A_\Delta$, and
the two placements use $\Gamma$ and $C_{\Delta'}$, respectively, so
their copies are disjoint. With $h=|\headset_\Delta(\Gamma)|$, the
number of points is $h+(n_\Delta-h-1)=n_\Delta-1$, as required.

\proofstep{Necessity}
Fix a witnessing alternating path on a placement $Q$. If the direct
test fails, reverse the path if necessary so that
$\SH(A_\Delta\setminus\{b\},Q)$ fails, and apply Lemma~\ref{lem:initial}
with $X=A_\Delta$ and $(e,f)=(a,b)$, obtaining $Y$ and $F$. It remains
to pass from the block of copies $Y$ to a block of coordinates.

First, every copy of a coordinate represented in $Y$ belongs to $Y$.
Indeed, each point in the initial segment is immediately preceded on
the path by a confined vertex, which sees all copies of the same
coordinate, so a copy outside $Y$ would contradict confinement.
Consequently, the nearest points outside $Y$ before and after it in
coordinate order, when present, have coordinates strictly outside the
range occupied by $Y$. Let $\Gamma$ consist of all elements of
$C_\Delta$ strictly between these outside coordinates, omitting a
bound if the corresponding outside point is absent. Thus $\Gamma$ also
contains any unused coordinates in this range.

Next, $F=\headset_\Delta(\Gamma)$. A vertex confined to $Y$ has a
neighbor in $Y$; if its residual trace extended past a boundary of
$\Gamma$, it would contain that boundary coordinate and see an outside
point. Conversely, a vertex with residual trace inside $\Gamma$ sees
only copies of $Y$. The initial segment has $h=|Y|$ points, and the
proper containment $Y\subsetneq Q$ gives $1\le h\le n_\Delta-2$, so
$\Gamma$ is feasible. The next vertex $y$ sees the last point of the
segment and the next point outside $Y$; in particular $y\ne b$. The
suffix from $y$ to $b$ uses just $A_{\Delta'}$ and points outside
$\Gamma$. Since $Y$ is a witnessing placement on $\Gamma$ and
$y$ sees one of its extreme copies by Lemma~\ref{lem:initial}, the coordinate of that copy belongs
to $\outset_\Delta(\Gamma)$. This establishes all requirements
of~\eqref{eq:rec}.
\end{proof}

\subsection{Why two blocks suffice}

Each split in Lemma~\ref{lem:rec} deletes a block in the surviving
order. To bound the number of states, we need to count blocks in
the original order. The same argument will apply to individual
points in Section~\ref{sec:weighted}.

\begin{lemma}[At most two blocks]\label{lem:twoblocks}
Start with all positions present in a finite linear order and two
labeled endpoints whose neighborhoods are consecutive. At each step
choose one end and delete a block of surviving positions containing
the nonempty surviving neighborhood of its endpoint. The new endpoint
at that end is an interval seeing both a position in the removed block
and a position that survives the step.
After any number of steps the deleted set has at most two maximal
blocks in the original order.
\end{lemma}
\begin{proof}
Fix a sequence of steps and let $D$ be the set deleted so far.
Each removed block lies in one maximal block of $D$, since any
missing positions between its extremes were already deleted.

Consider two successive steps at the same end, allowing intervening
steps at the other end. The endpoint introduced by the first step
sees a position removed at each of the two steps. Its entire original
neighborhood lies in $D$, since the second step removes all its
remaining neighbors. This consecutive neighborhood joins the two
removed blocks inside $D$. Thus all deletions at each end lie in
one maximal block of $D$, and there are only two ends.
\end{proof}

In~\eqref{eq:rec} the positions are coordinates. Membership in
$\headset_\Delta(\Gamma)$ puts all surviving neighbors of $a$ in
$\Gamma$, and $y$ sees both an exit in $\Gamma$ and a coordinate
in $C_{\Delta'}$. The labels follow the ends even when we reverse
the path.

\section{Hamiltonian paths in interval graphs}\label{sec:intervalalgorithm}

We now turn Lemma~\ref{lem:rec} into an algorithm. The recursion
builds the path from both ends at once. A state consists of the set
$\Delta$ of coordinates used up so far and the two current endpoints
$a,b$. In one step, one of the two ends removes a piece: a block
$\Gamma$ of still available coordinates, together with all intervals
whose remaining coordinates lie in $\Gamma$. The piece is completed
without looking at the rest of the graph, and only one coordinate of
$\Gamma$ has to be seen by the next endpoint. When the two strict Hall
tests succeed for the current endpoints, the remaining intervals are
joined directly.

Two observations make this efficient. First, every test in the
recursion asks whether some placement of copies satisfies a family of
strict Hall inequalities. On an ordered set of coordinates such a test
reduces to lower bounds on the number of copies in each block, which
are checked by a longest path computation (Section~\ref{sec:local}).
Second, by Lemma~\ref{lem:twoblocks} the deleted coordinates form
at most two blocks in the original order. Hence a state is described
by at most two blocks and two endpoints, giving polynomially many states
(Section~\ref{sec:dp}).

\begin{example}[A run of the recursion]\label{ex:run}
Take the six intervals
\[
 I_s=[2,2],\quad I_a=[1,3],\quad I_b=[3,5],\quad I_c=[1,4],\quad
 I_d=[1,5],\quad I_t=[5,5]
\]
with prescribed ends $s,t$ (Figure~\ref{fig:run}). Then
$C=\{2,3,4,5\}$. The direct test fails at the start. After deleting
$t$, the intervals $s,a,c$ have their traces inside $\{2,3,4\}$, so
Lemma~\ref{lem:lower} below asks for at least four copies there. After
deleting $s$, the interval $t$ asks for at least two copies at $5$. A
common placement would need six copies, but only $n-1=5$ are
available. Here is one possible sequence of splits.
\begin{enumerate}
\item The first end removes $\Gamma=\{2\}$. The only interval with
trace inside $\Gamma$ is $s$, the piece is $s,(2,1)$, and the exit
coordinate $2$ is seen by $a$.
\item From the state $(\{2\};a,t)$ the first end removes
$\Gamma=\{3\}$. The remaining trace of $a$ is $\{3\}$, so the piece is
$a,(3,1)$, and the exit coordinate $3$ is seen by $b$.
\item From the state $(\{2,3\};b,t)$ the second end removes
$\Gamma=\{5\}$. The piece is $t,(5,1)$, and $5$ is seen by $d$.
\end{enumerate}
Now $\Delta=\{2,3,5\}$ consists of two blocks separated by the
coordinate $4$, and the remaining intervals $b,c,d$ all have remaining
trace $\{4\}$. Two copies at $4$ pass the direct test for the ends
$b,d$ and give $b,(4,1),c,(4,2),d$. Concatenating the pieces gives the
alternating path
\[
 s,(2,1),a,(3,1),b,(4,1),c,(4,2),d,(5,1),t,
\]
so $s,a,b,c,d,t$ is a Hamiltonian path of the interval graph.
The two deleted blocks illustrate a possible state. A different run
can remove $\{2,3,4\}$ at once, using $s,(2,1),a,(2,2),c,(3,1)$,
and finish with $b,(5,1),d,(5,2),t$.
\end{example}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.45cm,y=.52cm,font=\small]
\fill[navy!10] (1.6,-.6) rectangle (2.4,6.6);
\fill[navy!10] (2.6,-.6) rectangle (3.4,6.6);
\fill[rust!12] (4.6,-.6) rectangle (5.4,6.6);
\node[navy] at (2,7.1) {step 1};
\node[navy] at (3,7.1) {step 2};
\node[rust] at (5,7.1) {step 3};
\node[teal] at (4,7.1) {direct};
\draw[gray] (.6,0)--(5.6,0);
\foreach \x in {1,...,5} \node[below] at (\x,-.05) {$\x$};
\foreach \x in {2,...,5} \fill (\x,0) circle (2pt);
\foreach \lo/\hi/\row/\lab in {2/2/6/s,1/3/5/a,3/5/4/b,1/4/3/c,1/5/2/d,5/5/1/t}{
 \draw[navy,very thick] (\lo,\row)--(\hi,\row);
 \fill[navy] (\lo,\row) circle (1.8pt);
 \fill[navy] (\hi,\row) circle (1.8pt);
 \node[anchor=east] at (.75,\row) {$\lab$};}
\end{tikzpicture}
\caption{The run in Example~\ref{ex:run}. Dots on the axis are the
coordinates in $C$. The first end removes the shaded coordinates $2$
and $3$, the second end removes $5$, and the remaining intervals
$b,c,d$ are joined through two copies at coordinate $4$.}
\label{fig:run}
\end{figure}

We now state the result of this section and then prove it.

\begin{theorem}[Interval graph algorithm]\label{th:ivtime}
Given an interval model on $n\ge2$ vertices and two possibly
overlapping subsets $S_1,S_2$ of its vertices, one can decide whether
there is a Hamiltonian path with distinct ends in $S_1,S_2$ and, if so,
construct both a path and a vector satisfying~\eqref{eq:ivmulti} in
$O(n^9)$ time. Within the same time bound one can decide
the problem for all pairs $S_1=\{s\}$, $S_2=\{t\}$ simultaneously.
\end{theorem}

The algorithm does not enumerate the weak compositions of $n-1$ or the
cuts in~\eqref{eq:ivmulti}.

\subsection{Local placement tests}\label{sec:local}

Fix $\Delta$ with $n_\Delta\ge2$. Renumber the
coordinates of $C_\Delta$ from $1$ through $d$ in increasing order.
Let $[\alpha_v,\omega_v]$ be the index interval of $\trace_\Delta(v)$ for
$v\in A_\Delta$. In this section blocks are expressed in these indices.

\subsubsection{Strict Hall inequalities as lower bounds on point counts}

All three tests ask whether some placement of copies satisfies strict
Hall inequalities. The first lemma turns these inequalities into lower
bounds on the number of copies in each block of coordinates, and the
second decides such lower bounds by a longest path computation.

\begin{lemma}\label{lem:lower}
Let $W$ consist of $h\ge1$ vertices, each with a nonempty consecutive
trace on an ordered coordinate set. For each block $\Gamma$ let $k_W(\Gamma)$ count the
vertices whose entire trace is contained in $\Gamma$. A placement of
exactly $h$ copies with multiplicities $z$ satisfies $\SH(W,Q)$,
where $Q$ denotes the copies, if and only if
\begin{equation}\label{eq:lower}
 z(\Gamma)\ \ge\ \lambda_W(\Gamma):=\min\{h,k_W(\Gamma)+\ind{k_W(\Gamma)>0}\}
 \qquad\text{for every block }\Gamma.
\end{equation}
\end{lemma}
\begin{proof}
For necessity, take a block with $k_W(\Gamma)>0$. A vertex whose trace
lies in $\Gamma$ needs at least one point there, so $z(\Gamma)\ge1$. If
moreover $z(\Gamma)<h$, apply strict Hall to the copies at coordinates
in $\Gamma$: all $k_W(\Gamma)$ vertices are confined to them, giving
$k_W(\Gamma)\le z(\Gamma)-1$. In the remaining cases $z(\Gamma)=h$ and
$k_W(\Gamma)=0$ the inequality holds directly.

For sufficiency, applying~\eqref{eq:lower} to each vertex's own trace
excludes empty point neighborhoods. Let $Y$ be a nonempty proper subset
of the copies $Q$; we bound the number of vertices confined to $Y$ by
$|Y|-1$. If there are none, this is immediate. Otherwise take the
union of the traces of all vertices confined to $Y$ and split it into
its maximal blocks $\Gamma_1,\ldots,\Gamma_r$. Every copy at a
coordinate of this union belongs to $Y$, including tied copies, since
the vertex covering that coordinate would otherwise have a neighbor
outside $Y$. Every confined vertex has its trace in a single block, and
each block contains an entire trace. In particular
$0<z(\Gamma_i)\le |Y|<h$, so $z(\Gamma_i)\ge k_W(\Gamma_i)+1$, and
summing over the disjoint blocks bounds the number of confined
vertices by $|Y|-r\le |Y|-1$.
\end{proof}

\begin{lemma}[Minimum prefix counts]\label{lem:prefix}
Let $\lambda(i,j)$ be a nonnegative integer lower bound on the
number of copies in every $[i,j]\subseteq[1,d]$. Put
\begin{equation}\label{eq:prefix}
 \mathrm{cnt}_{0}=0,\qquad \mathrm{cnt}_{j}=\max_{1\le i\le j}\{\mathrm{cnt}_{i-1}+\lambda(i,j)\}.
\end{equation}
The sequence $(\mathrm{cnt}_{j})$ is the coordinatewise minimum feasible sequence
of cumulative counts. It equals the maximum sum of the lower bounds
over consecutive partitions of each prefix $[1,j]$.
If the full-range bound is $h$, a placement of exactly $h$ copies
exists if and only if $\mathrm{cnt}_{d}=h$.
\end{lemma}
\begin{proof}
Consider the acyclic graph on vertices $0,\ldots,d$ in which each arc
$(i-1,j)$, $1\le i\le j$, has weight $\lambda(i,j)$. Feasible
cumulative counts start at zero and increase along each arc by at least
its weight, so they dominate the longest-path distances from $0$, which
are given by~\eqref{eq:prefix} and themselves satisfy all the bounds. The arcs $(j-1,j)$
ensure nonnegative multiplicities $\mathrm{cnt}_{j}-\mathrm{cnt}_{j-1}$. Paths to $j$
correspond exactly to consecutive partitions of $[1,j]$.
Finally $\mathrm{cnt}_{d}\ge h$ by the full-range arc, giving the stated test.
\end{proof}

Every placement found by these tests is explicit: the minimum
feasible cumulative counts $\mathrm{cnt}_{j}$ give the multiplicities
$z_j=\mathrm{cnt}_{j}-\mathrm{cnt}_{j-1}$.

The lower bounds of Lemma~\ref{lem:lower} depend only on the counts
$k_W(\Gamma)$. For a family $W$ whose traces lie on a coordinate set
of size $d'$, the counts of all blocks are obtained in $O(|W|+d'^2)$
time. First count, for each index pair $(\alpha,\omega)$, the members of
$W$ with trace $[\alpha,\omega]$, and then use
\[
 k_W([i,j])=k_W([i+1,j])+k_W([i,j-1])-k_W([i+1,j-1])+\#\{x\in W:\text{trace }[i,j]\}.
\]
Use zero for empty ranges. The recurrence~\eqref{eq:prefix} then takes $O(d'^2)$ time.

\begin{corollary}[Local tests]\label{cor:localtests}
Fix $\Delta$ and compute the counts $k=k_{A_\Delta}$ of all blocks of
$C_\Delta$ in $O(n^2)$ time. Then each of the following can be decided,
and a witnessing placement constructed, in $O(n^2)$ time.
\begin{enumerate}
\item[\rm(i)] Whether a block $\Gamma$ of $C_\Delta$ is feasible at $\Delta$.
\item[\rm(ii)] Whether a given coordinate $c$ belongs to
$\outset_\Delta(\Gamma)$ for a feasible block $\Gamma$.
\item[\rm(iii)] Whether $\dir_\Delta(a,b)$ holds for distinct $a,b\in A_\Delta$.
\end{enumerate}
\end{corollary}
\begin{proof}
(i) Put $W=\headset_\Delta(\Gamma)$ and $h=|W|$, and check
$1\le h\le n_\Delta-2$. The traces of members of $W$ lie in $\Gamma$, so
Lemma~\ref{lem:lower} on the coordinate set $\Gamma$ turns $\SH(W,Q)$ into
the lower bounds $\lambda_W$. A vertex of $A_\Delta$ whose trace lies in
a subblock of $\Gamma$ belongs to $W$, so $k_W=k$ on these blocks. The
full block confines all $h$ vertices, so its bound is $h$, and
Lemma~\ref{lem:prefix} decides whether $h$ copies suffice.

(ii) Let $\Gamma=[i,j]$ and $i\le c\le j$. The coordinate $c$ is the
smallest coordinate of a witnessing placement exactly when some
placement of $h$ copies on $[c,j]$ with at least one copy at $c$
satisfies $\SH(W,Q)$. If some member of $W$ has no coordinate in
$[c,j]$, no such placement exists. Otherwise apply
Lemma~\ref{lem:lower} to the coordinate set $[c,j]$ and the restricted
traces, raise the bound on the singleton block $\{c\}$ to at least one,
and apply Lemma~\ref{lem:prefix}. The full-range bound remains $h$.
The counts for the restricted traces are computed afresh in $O(n^2)$
time. Largest coordinates are handled symmetrically on $[i,c]$.

(iii) Put $W_a=A_\Delta\setminus\{a\}$ and $W_b=A_\Delta\setminus\{b\}$.
Both have $n_\Delta-1$ members, all with nonempty traces, and
$k_{W_a}(\Gamma)=k(\Gamma)-\ind{\trace_\Delta(a)\subseteq\Gamma}$. By
Lemma~\ref{lem:lower}, one placement of $n_\Delta-1$ copies satisfies
both strict tests if and only if it satisfies the lower bounds
$\max\{\lambda_{W_a}(\Gamma),\lambda_{W_b}(\Gamma)\}$. Both full-range
bounds equal $n_\Delta-1$, so Lemma~\ref{lem:prefix} applies again.
\end{proof}

\subsection{A recursion over at most two deleted blocks}\label{sec:dp}

For $\Delta\subseteq C$ with at most two maximal blocks in $C$ and
distinct $a,b\in A_\Delta$, define $\mathrm{Rec}_\Delta(a,b)$ recursively.
It is true if $\dir_\Delta(a,b)$ holds or, after possibly interchanging
$a,b$, there is a block $\Gamma$ feasible at $\Delta$ such that
$\Delta'=\Delta\cup\Gamma$ again has at most two maximal blocks in $C$,
\[
 a\in\headset_\Delta(\Gamma),\qquad b\in A_{\Delta'},\qquad
 \exists\,y\in A_{\Delta'}\setminus\{b\}\quad
 \trace(y)\cap\outset_\Delta(\Gamma)\ne\varnothing
 \ \text{ and }\ \mathrm{Rec}_{\Delta'}(y,b).
\]
The recursion is well founded because $\Delta'$ strictly contains $\Delta$.
It is Lemma~\ref{lem:rec} with the deleted sets restricted.

\begin{lemma}\label{lem:restricted}
Whenever $\mathrm{Rec}_\Delta(a,b)$ is true, so is $\pathok_\Delta(a,b)$.
Conversely, $\pathok_\varnothing(a,b)$ implies $\mathrm{Rec}_\varnothing(a,b)$.
\end{lemma}
\begin{proof}
The first statement follows by induction on $|C\setminus\Delta|$ from the
sufficiency part of Lemma~\ref{lem:rec}.

For the converse fix a Hamiltonian $a$--$b$ path of $G$. Starting from
$(\varnothing;a,b)$ and this path, repeat the following. If the direct
test holds at the current state, stop. Otherwise the necessity part of
Lemma~\ref{lem:rec} supplies, after possibly interchanging the current
endpoints, a feasible block $\Gamma$, a vertex $y$ and a residual path
from $y$ to the other endpoint. This path is a suffix of the current
residual path. Continue with this state and this suffix, and label the
step by the role of the endpoint that moved. Every step deletes at
least one coordinate, so the process ends at a state where the direct
test holds. Each step satisfies the conditions of~\eqref{eq:rec}. By
Lemma~\ref{lem:twoblocks}, every deleted set in this sequence has at
most two maximal blocks in $C$. Hence, by backward induction along the
sequence, $\mathrm{Rec}$ is true at every state, in particular at
$(\varnothing;a,b)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ivtime}]
By Lemma~\ref{lem:restricted}, a pair $s,t$ passes exactly when
$\mathrm{Rec}_\varnothing(s,t)$ is true. The values $\mathrm{Rec}_\Delta(a,b)$ do
not depend on $s,t$. We compute all of them, processing the sets
$\Delta$ in order of decreasing size. A set consists of at most two
blocks of $C$, so there are $O(n^4)$ sets, and every value
$\mathrm{Rec}_{\Delta'}$ needed for $\Delta$ is already known.

\proofstep{Local data for one set}
Fix $\Delta$. For each of the $O(n^2)$ blocks $\Gamma$ of $C_\Delta$, test
feasibility, list $\headset_\Delta(\Gamma)$ and $A_{\Delta'}$, and test
every coordinate of $\Gamma$ for membership in $\outset_\Delta(\Gamma)$.
By Corollary~\ref{cor:localtests} this takes $O(n^3)$ time per block.
Store prefix sums of the exit marks along $C_\Delta$, so that
$\trace(y)\cap\outset_\Delta(\Gamma)\ne\varnothing$ is tested in constant
time. For each block scan $C$ once to store the boundaries of the
at most two maximal blocks of $\Delta'$, or flag the transition if
there are more. The boundaries index the child table directly.
The local data of $\Delta$ take $O(n^5)$ time.

\proofstep{The values for one set}
For each of the $O(n^2)$ ordered pairs $a,b$, test $\dir_\Delta(a,b)$ in
$O(n^2)$ time. For the recursive clause try both orientations, all
$O(n^2)$ blocks $\Gamma$ and all $O(n)$ vertices $y$. Each combination
is checked in constant time from the local data and the stored values
of $\mathrm{Rec}_{\Delta'}$. This takes $O(n^5)$ time per set.

Over all $O(n^4)$ sets the total time is $O(n^9)$. A query with candidate sets
$S_1,S_2$ inspects at most $n^2$ entries.

\proofstep{Construction}
For a passing pair, follow a sequence of true states. At each of the
at most $n$ steps, find a block $\Gamma$ and a vertex $y$ satisfying the
clause in $O(n^3)$ time from the stored data, take a witnessing placement
on $\Gamma$ whose smallest or largest coordinate is seen by $y$, and use
Lemma~\ref{lem:exit}. At the final state take the common placement of
Corollary~\ref{cor:localtests}(iii) and use Corollary~\ref{cor:strict}(b).
Recomputing the local data for the $O(n)$ sets on this sequence costs
$O(n^6)$ time. Corollary~\ref{cor:strict} costs $O(n^3)$ time per
piece, using augmenting paths for the matching in Lemma~\ref{lem:gap}
and at most one exchange per gap. Concatenating the
pieces as in the sufficiency proof of Lemma~\ref{lem:rec} and
suppressing all copies gives the path in $G$. Let $z$ count the copies in this alternating path. Since it spans
$B_z$, necessity in Theorem~\ref{th:sets} and the fixed-$z$ implication
(ii)$\Rightarrow$(iii) in the proof of Theorem~\ref{th:ivcut} give
\eqref{eq:ivmulti} for this very vector.
\end{proof}

Theorem~\ref{th:ivtime} with $S_1=\{s\}$ and $S_2=\{t\}$ proves
Theorem~\ref{main:interval}.

\section{Maximum-weight paths with prescribed endpoints}\label{sec:weighted}

We now allow vertices to be omitted and give the vertices arbitrary
rational weights. By Lemma~\ref{lem:fixedgraph}, an interval graph can
be replaced by a convex bipartite graph of linear size, so we work with
a convex bipartite graph $B=(U\sqcup P,E)$ throughout this section and
write $n_B=|U|+|P|$. Section~\ref{sec:outer} adapts the decomposition
of Section~\ref{sec:recurrence} to paths that may skip vertices.
Section~\ref{sec:bonuses} shows that the resulting recursion only
needs deleted sets with at most two blocks. The remaining subsections
solve the local optimization problems that the recursion asks for.

\subsection{Variable vertex sets and signed weights}\label{sec:outer}

We now adapt the recurrence of Section~\ref{sec:recurrence} to the
convex bipartite graph $B$ with vertex weights $w$.
The prescribed endpoints $s,t$ are distinct members of $U$. We call
them \emph{terminals} to distinguish them from the current endpoints
$a,b$ of a residual problem. The \emph{support} of a path is its
vertex set, including its vertices on both sides. We may discard
isolated vertices, reporting infeasibility if either endpoint is
isolated. For a set $L$ let $w(L)=\sum_{v\in L} w(v)$.
An impossible maximum has value $-\infty$, which is absorbing under
addition. Unlike the preceding placement problem, a point of $P$
is a single vertex and can be used at most once.

As in Section~\ref{sec:recurrence}, the decomposition deletes points
as it goes. Here $D$ records deleted point vertices, whereas in the
placement problem $\Delta$ recorded deleted coordinates, each of which
could carry several copies. For $D\subseteq P$ write
\[
 P_D=P\setminus D,\qquad U_D=\{x\in U:N(x)\cap P_D\ne\varnothing\}.
\]
For a nonempty proper block $J$ of $P_D$ let
$\headset_D(J)=\{x\in U_D:N(x)\cap P_D\subseteq J\}$.
The set $D$ includes all points in the regions already processed,
including points that were not selected. On the residual graph
$B[U_D\cup P_D]$ let $\wval(D;a,b)$ be the maximum weight of a path
with distinct endpoints $a,b\in U_D$. Mirroring the direct completion
and the removal of a piece in Section~\ref{sec:recurrence}, we
introduce two local maxima.

\begin{definition}\label{def:local}
The value $\finish(D;a,b)$ is the maximum of $w(X)+w(Y)$ over
$\{a,b\}\subseteq X\subseteq U_D$ and $\varnothing\ne Y\subseteq P_D$
such that $|X|=|Y|+1$ and
\[
 \SH(X\setminus\{a\},Y),\qquad \SH(X\setminus\{b\},Y).
\]
For $e\in \headset_D(J)$ and $u\in U_{D\cup J}$, let $\piece(D;e,J,u)$
be the maximum of $w(A)+w(Y_0)$ over $e\in A\subseteq \headset_D(J)$ and
$\varnothing\ne Y_0\subseteq J$ such that $|A|=|Y_0|$,
$\SH(A,Y_0)$ holds, and $u$ sees $\min Y_0$ or $\max Y_0$.
The weight of $u$ is excluded.
\end{definition}

The recurrence for $\wval$ now has the same shape as
Lemma~\ref{lem:rec}, with maxima in place of existence.

\begin{lemma}\label{lem:optrec}
For $a,b$ as above,
\begin{equation}\label{eq:optrec}
\begin{split}
 \wval(D;a,b)=\max\big\{&\finish(D;a,b),\\
 &\max_{e,f,J,u}\big(\piece(D;e,J,u)+\wval(D\cup J;u,f)\big)\big\}.
\end{split}
\end{equation}
Here $(e,f)$ ranges over $(a,b),(b,a)$, $J$ is a nonempty proper
block of $P_D$, $e\in \headset_D(J)$, and $u,f$ are distinct members of
$U_{D\cup J}$ with $u$ seeing $J$.
\end{lemma}

\begin{proof}
Every finite term is attained by a path. Corollary~\ref{cor:strict}(b)
realizes the first term. For a split term, part~(a) gives a path
starting at $e$ and ending at an extreme point of $Y_0$ seen by $u$;
we join that point to $u$ and follow the child path. The point sets
are disjoint and $U_{D\cup J}=U_D\setminus \headset_D(J)$, so the two
paths share no vertex and the weights add.

For the converse take an optimal path with selected sides $X,Y$; it
is a spanning path of the induced graph on its support $X\cup Y$. If
the two strict tests hold on this support, the first term suffices.
Otherwise orient the path from $e$ to $f$ so that the strict test
after deleting $f$ fails, and apply Lemma~\ref{lem:initial} on this
support with $Q=Y$. Denote its initial block by $Y_0$ and its confined
family by $F$, so that $e\in F$, $|F|=|Y_0|$ and $\SH(F,Y_0)$ holds.
The remaining issue is how to account for the points and vertices that
the path omits.

As in Lemma~\ref{lem:rec}, we enlarge $Y_0$ to a block of $P_D$: take
all points strictly between the nearest selected points before and
after $Y_0$ in the order of $P_D$, dropping a boundary if absent. This
gives a proper block $J$ with $Y\cap J=Y_0$. Each $x\in F$ sees a
point of $Y_0$, so if $N(x)\cap P_D$ extended outside $J$, consecutiveness in
$P_D$ would force $x$ to see a selected boundary point. Conversely, every selected vertex
confined to $J$ is confined to $Y_0$ on the support. Hence
$X\cap \headset_D(J)=F$. By Lemma~\ref{lem:initial}, the next vertex
$u$ sees an extreme of $Y_0$ and a point of $Y\setminus J$, so $u\ne f$
and $u\in U_{D\cup J}$. Only $F$ and $Y_0$ contribute to the weight of
the piece, and the remaining path is feasible in the child. This
proves the other inequality, without any assumption on the signs of
the omitted weights.
\end{proof}

The next example shows why a removed block may contain points that
the path does not use.

\begin{example}[Omitting a point inside a removed block]\label{ex:skip}
Let $P=\{1,2,3\}$, with point weights $1,-10,1$. On the other
side take $s=[1,1]$, $t=[3,3]$, and two distinct intervals $x,y$ both represented by $[1,3]$. All four have weight
one. Any $s$--$t$ path uses $1$ and $3$. Using point $2$ as well
forces all four intervals and yields $-4$. Omitting it leaves three
intervals and gives weight $5$, attained by $s,1,y,3,t$. In
\eqref{eq:optrec} the first block may be $J=\{1,2\}$. It confines
only $s$. The selected piece $s,1$ attaches to $y$, and the child
uses $y,3,t$. The point $2$ is deleted without being charged.
\end{example}

\subsection{A forward computation over at most two blocks}\label{sec:bonuses}

Unrolling~\eqref{eq:optrec} expresses $\wval(\varnothing;s,t)$ as a
maximum over finite sequences of split terms followed by one
completion. We organize this maximum as a forward computation and
show that only deleted sets with at most two blocks occur.

Keep the endpoints in the order of their original roles. Let
$\Acc_D(a,b)$ be the maximum weight already consumed on reaching
$(D;a,b)$ from $(\varnothing;s,t)$ by split terms of~\eqref{eq:optrec},
or $-\infty$ if this state cannot be reached. Neither current endpoint
is charged, and the two current endpoints are always distinct.
Initialize $\Acc_\varnothing(s,t)=0$. A split at the first end offers
$\Acc_D(a,b)+\piece(D;a,J,u)$ to $\Acc_{D\cup J}(u,b)$, and a split at
the second end offers $\Acc_D(a,b)+\piece(D;b,J,u)$ to
$\Acc_{D\cup J}(a,u)$. Each offer takes a maximum. Since $|D|$
increases, processing the sets $D$ in order of increasing size
computes all entries. By Lemma~\ref{lem:optrec}, the largest final
value $\Acc_D(a,b)+\finish(D;a,b)$ equals $\wval(\varnothing;s,t)$.

Apply Lemma~\ref{lem:twoblocks} with the points of $P$ as positions.
In~\eqref{eq:optrec}, $e\in\headset_D(J)$ means that $e$ has a
nonempty surviving neighborhood contained in $J$, and its replacement
$u$ sees both $J$ and $P_{D\cup J}$.
Consequently we may restrict the computation to the $O(|P|^4)$ sets
$D$ consisting of at most two blocks, discarding any offer to a set
with more blocks. Every prefix of a sequence of splits is again such a
sequence, so no reachable state is lost. The remaining subsections
compute the local values $\finish(D;a,b)$ and $\piece(D;e,J,u)$ for
given arguments.

\subsection{The local problems}

Fix the deleted points $D$. The remaining graph has interval
vertices $U_D$ and points $P_D$. We can omit vertices on either
side.

The forward computation of Section~\ref{sec:bonuses} needs two local
values from Definition~\ref{def:local}, always for given vertices.
\begin{itemize}
\item \emph{Finish the path}, $\finish(D;a,b)$. For the two given
endpoints, choose the other vertices of a path between them.
\item \emph{Remove one piece}, $\piece(D;e,J,u)$. For a given block,
starting vertex and successor, choose a piece that starts at $e$ and
can reach $u$, leaving the weight of $u$ for the remaining path.
\end{itemize}
In either case we optimize over selections certified by the strict
Hall tests of Definition~\ref{def:local}. The difficulty is that
all tests must use the same selection, although the assignments
may differ. We first explain how the tests act on a fixed selection
and then how to optimize over selections.

\paragraph{The idea in brief.}
Fix a selection of points $Q$ and of intervals $A$. Consecutive
selected points form \emph{gaps}, and an interval covers a gap if it
sees both of its points. Lemma~\ref{lem:robust} shows that the strict
Hall tests say exactly that every set of gaps is covered by more
selected intervals than it has gaps, with one extra interval required
when the set contains a \emph{marked} gap, one with points seen by
the endpoints on both sides. In
hypergraph language the gaps form a hyperforest, and they still do so
after any single marked gap is doubled. Such a family of inequalities
is equivalent to a few matching problems. There is one \emph{ordinary}
test in which every gap needs one interval, and for each gap one
\emph{increased} test in which only that gap needs more. Each of these
matching problems is solved by a greedy scan from left to right, which
always uses the available interval with the smallest right endpoint.

This suggests building the selection by a dynamic program over the
intervals in decreasing order of right endpoint. The interval with the
largest right endpoint is either omitted, or selected but not used by
the ordinary test, or used by the ordinary test at some gap. In the
last case the selection splits at that gap into a left and a right
subproblem. A subproblem must still know which intervals selected
higher up can serve its increased tests. These are the
\emph{auxiliary copies}, and a counting argument shows that at most two
of them are ever needed. Example~\ref{ex:increase} shows why the
increased tests have to be handled one gap at a time.

\subsection{Strict Hall inequalities on the gaps of a selection}

Number the $d=|P_D|$ available points from $1$ to $d$. We use
$Q$ for the selected points, as in Section~\ref{sec:prelim}, and
$A$ for the selected interval vertices. Let
$Q=\{p_1<\cdots<p_q\}$, where $q\ge1$ and $p_i$ is the index
of the $i$th selected point in $P_D$. Require every
member of $A$ to see at least one point of $Q$. The gaps
of $Q$ are the ordered pairs $(p_i,p_{i+1})$ for $1\le i<q$.
An interval covers a gap if it sees both its points.
For a set $T$ of gaps let $\mathrm{Cov}_A(T)$ be the set of intervals in
$A$ covering at least one gap of $T$.

Cutting $Q$ at the gaps in $T$ gives $|T|+1$ blocks. By
consecutiveness, an interval misses all these gaps exactly when
its selected neighbors lie in one block. This observation lets us
count the intervals covering $T$ in both local problems.

We distinguish a \emph{piece} with one role, its starting endpoint,
and a \emph{completion} with two roles, its distinct endpoints.
Write $\kappa$ for the number of roles, so $\kappa=1$ for a piece and
$\kappa=2$ for a completion. In either case
$|A|=q-1+\kappa$. A role is filled by a selected interval and no interval
fills two roles. A piece requires $\SH(A,Q)$ and has no marked
gaps. In a completion with endpoints $a,b$ we require both strict
tests after deleting one endpoint. Mark a gap $(i,j)$ if there is
a selected point seen by $a$ or $b$ on each side of the gap, with
$i$ on the left and $j$ on the right. The two points may be seen
by different endpoints.

\begin{lemma}[Gap counts for pieces and completions]\label{lem:robust}
Under the preceding size, incidence and role conditions, the
required strict tests hold if and only if every nonempty gap set
$T$ satisfies
\begin{equation}\label{eq:robust}
 |\mathrm{Cov}_A(T)|\ge |T|+1+
     \ind{T\text{ contains a marked gap}}.
\end{equation}
\end{lemma}
\begin{proof}
Cut at the gaps in $T$, obtaining $|T|+1$ blocks. Under the strict
tests each resulting block $L$ confines at most $|L|-1$ members
of $A$, with one possible exception. In a completion a block
confining both endpoints may confine $|L|$ members, since deleting
either endpoint removes one. For every other block in a completion we can delete
an endpoint outside its confined family. The exception occurs
exactly for a completion with no marked cut. Subtracting the sum
of these bounds from $|A|$ gives~\eqref{eq:robust}.

Conversely let $W$ be the family in any required strict test.
Then $|W|=q$ and $|\mathrm{Cov}_W(T)|\ge |T|+1$, since deleting an
endpoint can reduce the count only at a marked cut. For a nonempty
proper block $L$, take the $q-|L|$ gaps not internal to $L$.
At least $q-|L|+1$ members of $W$ cover one of them, leaving at
most $|L|-1$ confined to $L$. Sum over maximal blocks for an
arbitrary proper nonempty subset, using consecutiveness and
nonempty neighborhoods.
\end{proof}

\paragraph{Why increase one demand at a time?}
View each gap $g$ as a labeled hyperedge $E_g=\mathrm{Cov}_A(\{g\})$
on $A$. A hyperforest requires every nonempty family of edges to
cover more vertices than its size~\cite{FGST13}. Thus
\eqref{eq:robust} says that the gaps form a hyperforest and still
do so after duplicating any one marked edge. Indeed, including
both copies increases the edge count by one without changing the
union. For a piece the $q-1$ edges already form a hypertree on $q$
vertices.

In the \emph{ordinary test} each gap demands one unit. For each
gap $g$ there is also a separate \emph{increased test} in which
only $g$ changes its demand, to $2+\ind{g\text{ is marked}}$ units.
A test assigns each unit to a different interval covering its gap.
All units of a gap have identical neighbors. Adding the remaining
units of any represented gap therefore leaves the neighborhood
unchanged, so it suffices to check Hall's inequality for whole gaps.
By Hall's theorem~\cite{Hall}, all tests succeed exactly under
\eqref{eq:robust}. For any nonempty $T$, the largest demand on $T$
over the tests is its right-hand side, attained by increasing a
marked gap in $T$ if possible and any gap in $T$ otherwise. With
$q=1$ only the empty ordinary assignment is needed.

\begin{example}\label{ex:increase}
Take $Q=\{1,2,3\}$ and four intervals $[1,2],[2,3],[1,3],[1,3]$
with the last two as endpoints. Both gaps are marked. Use the first
two intervals in the ordinary test. In each increased test assign
the two endpoints to the two extra units of the designated gap.
Demanding three units at both gaps simultaneously would require
six distinct intervals and would reject this feasible completion.
\end{example}

\subsection{The local optimization table}\label{sec:localweight}

We now set up the dynamic program that optimizes over selections. Its
subproblems are indexed by a range of points and by a prefix of the
intervals in the order of their right endpoints. Order the available interval vertices by nondecreasing right endpoint,
breaking ties by a fixed order. Identify each interval with its
rank in this order. For $1\le k\le h_D=|U_D|$, let $[\ell_k,r_k]$
be the nonempty trace of interval $k$ on the available points.
Write $w_k^{\rm int}$ for its weight and $w_j^{\rm pt}$ for the
weight of point $j$.
Each role is \emph{permitted} at exactly one given interval. For a
piece starting at $e$ the single role is permitted only at $e$. For a
completion with endpoints $a,b$ the first role is permitted only at $a$
and the second only at $b$. A role adds no weight, and every selected
interval contributes its own weight.

For a completion, the marks depend only on two numbers. Put
\[
 \ell_{\min}=\min(\ell_a,\ell_b),\qquad r_{\max}=\max(r_a,r_b).
\]
Then $(i,j)$ is marked exactly when $\ell_{\min}\le i$ and
$j\le r_{\max}$. Indeed, an endpoint starting at or before $i$ either
sees $i$ or ends before it, in which case its required contact with
$Q$ lies further left; an endpoint with right end at least $j$
similarly meets $Q$ on the right. The converse follows from the
definitions. We keep this mark rule fixed throughout the recurrence,
even in a subproblem containing neither endpoint.

\paragraph{What a subproblem must remember.}
Before defining the table we illustrate which information must pass
from a subproblem to its children. In Example~\ref{ex:increase}, let $x$ and $y$ have traces $[1,2]$ and $[2,3]$, respectively, and let
$N(a)=N(b)=\{1,2,3\}$, with $a$ and $b$ distinct
vertices. Break the tie at right endpoint $3$ in the order $y,a,b$.
The following assignments use the same four vertices
and the same three points throughout.
\begin{center}
\begin{tabular}{lcc}
\hline
Test & Gap $(1,2)$ & Gap $(2,3)$\\
\hline
Ordinary & $x$ & $y$\\
Increase at $(1,2)$ & $x,a,b$ & $y$\\
Increase at $(2,3)$ & $x$ & $y,a,b$\\
\hline
\end{tabular}
\end{center}
Suppose we have already selected $a$ and $b$ and accounted for their
weights and roles. The ordinary assignment needs neither of them, but
for the increased tests we still need to know which gaps each can
cover. Both reach the last selected point, so it suffices to pass
their left endpoints, retaining both occurrences of $1$.

We call an interval selected in the current subproblem a
\emph{real interval}. An \emph{auxiliary copy} represents an interval
already selected and counted higher in the recursion; it reaches the
last selected point and may serve a unit only in an increased test.

The table separates the restrictions passed down to a subproblem
from the information it returns. For example, after setting aside
$a,b$ in the preceding example, the input is
$\loc(0,3,2,\{1,1\})$ (Figure~\ref{fig:local-demo}).
\begin{center}
\begin{tabular}{@{}lll@{}}
\hline
Input & Meaning & In this example\\
\hline
$p$ & Exclude points through $p$ & No points excluded\\
$v$ & Last selected point & Point $3$ is required\\
$k$ & Largest rank still available & Real intervals $x,y$\\
$\Aux$ & Starts of auxiliary copies & Two copies starting at $1$\\
\hline
\end{tabular}
\end{center}

\begin{definition}[Local state]\label{def:table}
A table $\loc(p,v,k,\Aux)$ has $0\le p<v\le d$, $0\le k\le h_D$,
and a multiset $\Aux$ of auxiliary copies. Each copy is recorded by its left
endpoint $z$ and extends through $v$, so it covers a gap $(i,j)$
of the selection exactly when $z\le i$. Equal copies are distinguished.
The table maximizes over the following choices.
\begin{enumerate}
\item Select $Q\subseteq(p,v]$ with $\max Q=v$. Select a set
$A\subseteq\{1,\ldots,k\}$ of real intervals with $\ell_x>p$ and
$[\ell_x,r_x]\cap Q\ne\varnothing$ for each $x\in A$.
\item Assign permitted roles to some members of $A$, at most one
per interval and at most one representative per role. Some roles
may still be missing.
\item The ordinary test on $Q$ must succeed using only $A$. Each
increased test must succeed using $A$ and the auxiliary copies in
$\Aux$, with a new assignment allowed in each test.
\end{enumerate}
Store the maximum sum of the selected point weights and real interval
weights separately for each output
\[
 \delta=|A|-(|Q|-1),\qquad
 \mathcal I=\{\text{indices of roles filled in }A\},\qquad
 \beta=\ind{\min Q\le r_{\max}}.
\]
Here $\mathcal I$ records the indices of the roles filled in this
subproblem. The bit $\beta$ tests whether the first selected point lies
at or before the right bound $r_{\max}$. It is omitted for a piece. Auxiliary copies contribute no
weight, role or interval count. Only outputs satisfying
\begin{equation}\label{eq:budget}
 0\le\delta,\qquad \delta+|\Aux|\le \kappa
\end{equation}
are stored. Missing entries have value $-\infty$.
\end{definition}

The ordinary test uses $|Q|-1$ real intervals, so $\delta$ counts
the real intervals it leaves unused; at the root $\delta=\kappa$ and
$\Aux=\varnothing$. The budget~\eqref{eq:budget} says that unused
real intervals and auxiliary copies together never exceed the number
of roles. We prove below that the child entries needed by a parent
respect this budget, so the table never has to choose among more
auxiliary copies than it can use.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.48cm,y=.60cm,font=\small]
\foreach \i in {1,2,3}{
 \draw[black!30,dotted] (\i,0)--(\i,4.5);
 \fill[navy] (\i,0) circle (2.5pt);
 \node[below] at (\i,0) {$\i$};}
\foreach \lo/\hi/\row/\lab in {1/2/4/x,2/3/3/y}{
 \draw[navy,very thick] (\lo,\row)--(\hi,\row);
 \foreach \i in {\lo,\hi} \fill[navy] (\i,\row) circle (2pt);
 \node[anchor=east] at (.84,\row) {$\lab$};}
\foreach \row/\lab in {2/a,1/b}{
 \draw[rust,very thick,dashed] (1,\row)--(3,\row);
 \node[anchor=east] at (.84,\row) {$\lab$};}
\draw[teal,thick] (2.5,-.45)--(2.5,4.6);
\node[anchor=west] at (3.36,4) {Real intervals $x,y$ of ranks $1,2$};
\node[anchor=west] at (3.36,3) {$y$ serves the boundary gap $(2,3)$};
\node[anchor=west] at (3.36,1.5) {Auxiliary copies of $a,b$ with $\Aux=\{1,1\}$};
\node[anchor=west] at (3.36,0) {$Q_L=\{1,2\}$ and $Q_R=\{3\}$};
\end{tikzpicture}
\caption{A split in $\loc(0,3,2,\{1,1\})$ for
Example~\ref{ex:increase}. The vertical line separates the two
selections. The dashed intervals are available only in increased
tests. Both can cover either gap.}\label{fig:local-demo}
\end{figure}

\noindent
In the example, processing $b$ and then $a$ in decreasing rank moves
the surplus $\delta$ from $2$ to $1$ to $0$, while $|\Aux|$ grows
from $0$ to $1$ to $2$. In the resulting state the two real intervals
serve the two ordinary units, and the roles of $a,b$ have already
been assigned outside this state.

\subsection{Transitions}

A state is computed by deciding the fate of interval $k$, the
available interval of largest rank. If it is omitted, we simply move to
rank $k-1$. If it is selected but unused in the ordinary assignment, it
can still help in the increased tests, so we pass it down as an
auxiliary copy. Only the third case, in which the ordinary assignment
uses $k$, requires a split.

Suppose the ordinary assignment uses $k$ at the gap $(i,j)$, and that
it is the greedy assignment that processes gaps from left to right and
always takes the least unused rank covering the current gap. Then no
unused lower rank starting at or before $i$ can help at a later gap,
since it would cover $(i,j)$ and take priority over $k$. This is why
the selection splits at $(i,j)$ and the right child need only consider
real intervals starting after $i$.

At $k=0$ the only possible selection is $Q=\{v\}$, $A=\varnothing$,
since no ordinary demand can be met. Its value is $w_v^{\rm pt}$, with
$\delta=0$, $\mathcal I=\varnothing$ and, when used, $\beta=\ind{v\le r_{\max}}$.

For $k>0$ take a maximum over the following three alternatives for
each output. Both alternatives that select interval $k$ require
$p<\ell_k\le v\le r_k$; they choose no role or one role permitted at
$k$, take the union of the child role sets and this new role, and
reject any repetition. Outputs violating~\eqref{eq:budget} are
discarded.

\proofstep{Omit interval $k$}
Copy the corresponding output of $\loc(p,v,k-1,\Aux)$.

\proofstep{Select $k$ without using it in the ordinary assignment}
When $|\Aux|<\kappa$, take a child output of
\[
 w_k^{\rm int}+\loc(p,v,k-1,\Aux\uplus\{\ell_k\}),
\]
increase its $\delta$ by one and retain its bit $\beta$. Here $\uplus$
denotes multiset union, and the additional copy represents the
selected interval in the increased tests.

\proofstep{Use $k$ at a boundary gap}
Try each $i$ with $\ell_k\le i<v$. The left child ends at $i$, and
the right child ends at $v$ and starts at a point $j>i$ determined by
its selection. The boundary gap $(i,j)$ is served by $k$ in the
ordinary test, but its increased test may need more intervals. In the greedy assignment that increases the boundary demand,
the choices before the boundary agree with the ordinary run.
Thus only $k$ and auxiliary copies starting at or before $i$ remain
eligible there, as proved in Lemma~\ref{lem:fixedtable}. Let $\Aux_{\le i}$ consist of all copies in
$\Aux\uplus\{\ell_k\}$ with left endpoint at most $i$, and require
\begin{equation}\label{eq:boundary}
 |\Aux_{\le i}|\ge 2+\ind{(i,j)\text{ is marked}} .
\end{equation}
One copy is reserved for the boundary and the others are passed to
the left child: delete one copy with largest left endpoint from
$\Aux_{\le i}$ to form $\Aux_L$, using a fixed rule for ties, and take a
pair of outputs in
\begin{equation}\label{eq:localsplit}
 w_k^{\rm int}+\loc(p,i,k-1,\Aux_L)+\loc(i,v,k-1,\Aux).
\end{equation}
The new $\delta$ is the sum of the child values, since the new
interval and the new gap cancel, and the bit $\beta$ is the
disjunction of the two child bits. For the fixed rule, the indicator
in~\eqref{eq:boundary} is $\ind{\ell_{\min}\le i}\beta_{\rm right}$,
and for a piece it is zero. In particular, $j$ need not be enumerated.

\paragraph{Tracing the split in Figure~\ref{fig:local-demo}.}
Here $k=2$ represents $y$ and $i=2$. The marked gap $(2,3)$
requires three distinct intervals in its increased test. The
multiset $\Aux_{\le 2}=\{1,1,2\}$ provides exactly these three. Reserving
the latest start, $2$, for the boundary leaves $\Aux_L=\{1,1\}$
for the left child. If the increase is at $(1,2)$, the left child
uses both copies and $y$ serves the boundary alone. If the increase
is at $(2,3)$, the left child uses $x$ alone and both copies are
available at the boundary. The right child selects only point $3$.
This is how the recurrence can pass a copy to both children while
using it at most once in any one test.

\subsection{Correctness for fixed marks}

The transitions rely on the greedy structure of the assignments. We
first record the two properties of the greedy rule that we use, and
then prove that the transitions compute the table.

\begin{lemma}[Ordered assignments]\label{lem:greedyweight}
Process gaps in increasing order, one unit at a time. Use the
least-ranked unused real interval covering the gap if one exists,
and otherwise an available auxiliary copy in tests allowing such
copies. This rule succeeds whenever the test is feasible.
Moreover, compared with the ordinary run, after increasing an
earlier demand the set of available unused real intervals of rank
less than $k$ at a later gap can only shrink.
\end{lemma}
\begin{proof}
List the demand units in gap order, keeping units of the same gap
together. Each interval covers a consecutive set of units, so the
problem is a convex bipartite matching, and the rule is Glover's
algorithm~\cite{Glover} on this order. Indeed, a smaller right endpoint
cannot give a later last eligible unit, and auxiliary copies, when
allowed, reach the final point; thus the stated priorities only break
ties among intervals whose last eligible units are earliest. Glover's
algorithm finds a matching covering every unit whenever one exists.

For the second claim, run the two tests side by side on the same real
intervals. A real interval covers a consecutive range of gaps, so it
becomes available at the start of this range and expires at its end,
in both runs alike. At a unit present in both runs, each nonempty set
of available ranks below $k$ loses its least element. If
$B_1\subseteq B_2$ are the two available sets and $x\in B_1$ survives,
some smaller member of $B_1$ was removed, so $x$ survives in $B_2$ as
well; if $B_1$ is empty, inclusion is immediate. The additional units
of the increased test only remove further elements from its run, so
its available set stays inside that of the ordinary run.
\end{proof}

\begin{lemma}\label{lem:fixedtable}
For a piece or a completion with the fixed mark rule, the transitions
compute the maxima of Definition~\ref{def:table}.
\end{lemma}
\begin{proof}
We induct on $k$ and show both inequalities between the transitions
and the maxima of Definition~\ref{def:table}. The base case and the
omission alternative are immediate from the definition. In the second
alternative, replace the extra auxiliary copy by the selected real
interval $k$ in whichever increased tests use it; the ordinary
assignment is unchanged, and $k$ sees $v$.

\proofstep{Combining two children}
We first show that two child entries combine into a feasible parent
selection. In~\eqref{eq:localsplit} the real intervals selected on the
left start at or before $i$, since they meet a left point, while those
selected on the right start strictly after $i$. Hence the real
selections are disjoint, and neither contains $k$. To join the
assignments, recall that $\Aux_{\le i}$ contains $k$ and the auxiliary
copies covering the boundary gap, and write $x^*$ for the copy removed
from $\Aux_{\le i}$ to obtain $\Aux_L$. The following table specifies,
for each test of the parent, which child assignments to use and how to
fill the boundary gap.
\begin{center}
\begin{tabular}{@{}llll@{}}
\hline
Increased demand & Left child & Boundary & Right child\\
\hline
None & Ordinary & $k$ & Ordinary\\
On the left & Increased & $x^*$ & Ordinary\\
At the boundary & Ordinary & Required copies from $\Aux_{\le i}$ & Ordinary\\
On the right & Ordinary & $k$ & Increased\\
\hline
\end{tabular}
\end{center}
No interval is used twice. Ordinary assignments use only their own
real intervals; the left increased assignment cannot use $x^*$, and the
right one may use all of $\Aux$ because $k$ serves the boundary. For a
boundary increase,~\eqref{eq:boundary} guarantees enough copies. Here
the copy of $k$ is interpreted as the real interval throughout.

\proofstep{Splitting a feasible selection}
Conversely, we show that every feasible selection is accounted for
by one of the alternatives. Suppose $k$ is selected. It sees a selected
point, so $p<\ell_k\le v$. If $Q$ is a singleton, $k$ sees $v$;
otherwise some real interval covers the last gap in the ordinary test,
so the largest selected right endpoint $r_k$ is at least $v$. Take a
greedy ordinary assignment as in Lemma~\ref{lem:greedyweight}. If $k$
is unused, then $\delta\ge1$ and, by~\eqref{eq:budget},
$|\Aux|<\kappa$. Moving $k$ to the auxiliary multiset keeps all
increased assignments available, and the decrease in $\delta$ exactly
offsets the extra copy. This gives the second alternative.

Otherwise let $(i,j)$ be the gap assigned to $k$, and divide the
remaining real intervals by whether they start at or before $i$ or
strictly later. Each interval in the first group meets the left
selection, because if its contact with $Q$ lies to the right, it also
sees $i$. Those in the second group meet only the right selection. The
ordinary assignment splits accordingly. Immediately before the
boundary no unused lower-ranked real interval covers it, since such an
interval would precede $k$ in the greedy rule. A member of the first
group usable at a later gap would also cover the boundary, so no such
member is used later.

It remains to restrict the increased tests, and we distinguish where
the increase lies. For the test increasing the boundary demand, the
earlier greedy choices agree with the ordinary ones, so all units at
the boundary must use $k$ or copies from $\Aux$ starting at or before
$i$. This proves~\eqref{eq:boundary}. For an increase to the left, the
inclusion in Lemma~\ref{lem:greedyweight} again excludes any
lower-ranked real interval at the boundary, so the unit there is served
by a member of $\Aux_{\le i}$. We may reserve the copy with latest start
for the boundary. If it already serves the boundary, keep it there.
If it was used on the left, exchange it with the
boundary copy, which begins no later and reaches the end. If it was
unused or assigned on the right, restrict to the prefix ending at the
boundary and replace the boundary copy. In either case the left
restriction uses only its own real intervals and copies of $\Aux_L$.
For an increase on the right, the greedy prefix through the boundary
equals the ordinary prefix. Hence $k$ is spent at the boundary, no left
real interval can help later, and all of $\Aux$ is available to the
right. These restrictions give exactly the required child tests.

Finally, the child entries used here respect the budget: both child
surpluses are nonnegative by their ordinary assignments, their sum is
the parent surplus, and $|\Aux_L|\le |\Aux|$. We may replace each child selection by a maximizing one with
the same output. The first right point $j$ may move within $(i,v]$,
but every boundary copy reaches $v$ and the boundary mark depends
on $j$ only through $\beta_{\rm right}$ for a completion. A piece
has no marks. Thus feasibility and the parent output are unchanged,
and induction proves optimality.
\end{proof}

\subsection{Reading off the local values}

\proofstep{Completions}
For given distinct $a,b\in U_D$, permit the first role only at $a$ and
the second only at $b$, and use the fixed mark rule with
$\ell_{\min}=\min(\ell_a,\ell_b)$ and $r_{\max}=\max(r_a,r_b)$. Read the entries
$\loc(0,v,h_D,\varnothing)$ with $\delta=2$ and $\mathcal I=\{1,2\}$,
maximizing over $v$ and the output bit $\beta$. By
Lemma~\ref{lem:fixedtable}, this is the maximum weight of a selection
$Q,A$ with $a,b\in A$, $|A|=|Q|+1$, every member of $A$ seeing $Q$, and
all ordinary and increased tests satisfied. By Lemma~\ref{lem:robust}
these are exactly the selections allowed in Definition~\ref{def:local},
so the maximum is $\finish(D;a,b)$.

\proofstep{Pieces}
Let $J=[i,j]$ be a nonempty proper block of $P_D$, let $e\in \headset_D(J)$,
and permit the single role only at $e$. Let $k_j$ be the number of
intervals with right endpoint at most $j$. The intervals of $\headset_D(J)$
are precisely those with rank at most $k_j$ and left endpoint greater
than $i-1$. Consequently, for each $i\le v\le j$, the output of
\[
 \loc(i-1,v,k_j,\varnothing)
 \qquad(\delta=1,\ \mathcal I=\{1\})
\]
is the best piece starting at $e$ whose largest point is $v$, again
by Lemmas~\ref{lem:fixedtable} and~\ref{lem:robust}. Reversing the
point order, recomputing the interval ranks and applying the same rule
gives the best piece whose smallest point is $v$. The value
$\piece(D;e,J,u)$ is the maximum of these entries over the points
$v\in J$ seen by $u$.

\proofstep{Size of the tables}
By~\eqref{eq:budget} a state has $|\Aux|\le \kappa\le 2$, and the number of
outputs per state is bounded by a constant. A state is given by
$p,v,k$ and at most two auxiliary starts, so a table has $O(n_B^5)$
states. Each state is computed from $O(n_B)$ split indices, each
combining constantly many pairs of child outputs. Hence one table takes
$O(n_B^6)$ operations. One completion table gives
$\finish(D;a,b)$. The forward and reversed piece tables for a starting
vertex $e$ contain the entries for all blocks $J$, so they give
$\piece(D;e,J,u)$ for all $J$ and $u$ in $O(n_B^4)$ further operations.

\begin{proof}[Proof of Theorem~\ref{main:weight}]
First let $s,t$ lie in $U$. The forward computation of
Section~\ref{sec:bonuses} is exact by Lemmas~\ref{lem:optrec}
and~\ref{lem:twoblocks}. Process the $O(n_B^4)$ deleted sets $D$ in order of
increasing size. For a fixed $D$, build the two piece tables for each
of the $O(n_B)$ starting vertices, in $O(n_B^7)$ operations, and keep the
resulting $O(n_B^4)$ piece values. For each of the $O(n_B^2)$ pairs $a,b$
with $\Acc_D(a,b)$ finite, build one completion table in $O(n_B^6)$
operations. Every state has $O(n_B^3)$ moves, given by a block $J$ and a
successor $u$, and each move is one addition and one comparison. Thus
a set $D$ costs $O(n_B^8)$ operations, and the total is $O(n_B^{12})$.

\proofstep{Recovering a path}
For every improved entry of $\Acc$ and for the best completion, store
the predecessor state and the arguments of the local value used.
Tracing these records back from the best completion visits at most
$n_B$ states. For each of them recompute the indicated local table,
storing a maximizing alternative for each finite output, and trace it
to recover the selected vertices of that piece or completion. This takes
$O(n_B^7)$ operations. Corollary~\ref{cor:strict} turns each of
them into a path, and the concatenation in the proof of
Lemma~\ref{lem:optrec} gives an optimal $s$--$t$ path. If every
completion has value $-\infty$, no feasible path exists.

\proofstep{Endpoint positions and interval graphs}
For every prescribed endpoint on $P$ add its own zero-weight
leaf on $U$ and prescribe that leaf in its place. Singleton
neighborhoods are consecutive. Extending a path by the new leaf
edges and deleting these edges are inverse operations on the
corresponding paths, preserving weight. At most two vertices are
added. For interval graphs use Lemma~\ref{lem:fixedgraph} with
the original weights on the interval side and zeros on the points.
Its size is linear and the projection preserves the objective.
Thus $n_B=O(n)$ in both reductions.

\proofstep{Arithmetic}
For rational inputs, scale by the product of the positive
denominators. This has bit length at most one plus the sum of their
bit lengths. Every finite stored value is the weight of a set of distinct
vertices, so its magnitude is at most $n_B$ times the largest absolute
scaled weight. All numbers therefore have polynomial bit length.
\end{proof}

\section{Concluding remarks and open problems}\label{sec:end}

The deletion criterion is sufficient on convex bipartite graphs.
For interval graphs the triangle with a pendant vertex in
Example~\ref{ex:triangle} explains why the same test on the original
vertices loses information. The multiplicity formulation retains
the missing coordinate information. Its quantifiers require one
integer vector to satisfy all the inequalities. Can one eliminate
the vector and obtain a condition stated directly in terms of
the ordered maximal cliques? Such a condition might also lead to a
much faster algorithm for a prescribed pair.

We have not tried to optimize the bounds $O(n^4)$, $O(n^9)$ and
$O(n^{12})$. Can local placement tests be shared across deleted sets?
Can the weighted algorithm avoid rebuilding the completion table
for each pair of current endpoints? For comparison, Hamiltonian cycles and Hamiltonian
paths without prescribed endpoints are solvable in linear time on
interval graphs~\cite{Keil85,AP90}.

\section*{Acknowledgments}
Parts of the arguments and of the text were developed with the help of
the AI assistants ChatGPT (OpenAI) and Claude (Anthropic). This manuscript is preliminary. The authors have not yet completed their verification of the proofs and
intend to revise the manuscript once that review is complete.

\end{document}